\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,left=25mm,right=25mm,top=27mm,bottom=27mm,includeheadfoot]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amscd}
\usepackage{microtype}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{arrowvertex}{23D0}
  \pdfglyphtounicode{arrowbt}{2193}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{hatwide}{005E}
  \pdfglyphtounicode{tildewide}{007E}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
\fi
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Controller degree at the boundary of simultaneous stabilization},
  pdfauthor={Haibo Lu},pdfsubject={Finite families of scalar rational plants}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\overline{\mathbb D}}
\newcommand{\HH}{\mathbb H}
\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm{i}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\wind}{wind}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\begin{document}
\raggedbottom
\title[Controller degree in simultaneous stabilization]{Controller degree at the boundary\\ of simultaneous stabilization}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{abstract}
How far must \(p\ge3\) distinct proper real rational scalar plants
move to admit a common internally stabilizing controller of degree
at most \(n\)? At boundary points where plant directions are pairwise
distinct on the unit circle, we prove that this distance is comparable
to \(1/n\) in the \(\nu\)-gap and the uniform norm on coprime factors.
Radial contraction attains this rate even among perturbations of
unrestricted degree.
For coprime polynomial rows \(v_i\), call \(R\) feasible if a
conjugation-symmetric holomorphic column avoids every \(\ker v_i(z)\)
on \(|z|<R\). Even with collisions, a family lies on the boundary
exactly when radius one is feasible and rational stabilization fails.
Fix \(0<a<b\). For feasible \(R\in[a,b]\) and \(0<\delta\le1/2\),
we obtain an integer polynomial
column \(u=(Y,X)^t\) with \(Y(e)\ne0\) at the image of infinity
and \(v_i(R(1-\delta)z)u(z)\ne0\) on \(|z|\le1\) for all \(i\).
The degree and coefficient bit lengths are \(O(\delta^{-1}\log(2/\delta))\),
with a computable constant for algebraic rows and endpoints.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Low-degree plants can require a common controller of arbitrarily high
degree. For a one-parameter family of pairs, Toker
\cite[Theorem~2]{Toker} proved that the least degree of a \emph{stable}
controller stabilizing both plants tends to infinity at the threshold
of stabilizability. Adding the zero plant imposes exactly this stability
requirement on the controller.

Fix a family at the threshold. How much must the plants change before
a controller of degree at most \(n\) suffices? We measure changes by
the \(\nu\)-gap between plants and the uniform norm on coprime factors.
We require internal stability of each loop, allowing unstable poles
in the plant and controller. The analytic formulation goes back to
Blondel, Gevers, Mortini and Rupp's avoidance criterion
\cite[Theorems~3.2 and~3.8]{BGMR}. Section~\ref{sec:model}
describes the feedback convention.

Write \(D_R=\{z\in\C:|z|<R\}\), \(\D=D_1\), and \(\T=\partial\D\).
Let \(V\) be an ordered family of \(p\) distinct scalar plants given by
real polynomial rows
\[
 v_i=(d_i,n_i),\qquad \gcd(d_i,n_i)=1,\qquad
 P_i=n_i/d_i,\qquad d_i(e)\ne0 .
\]
Here \(e=1\) in continuous time and \(e=0\) in discrete time.
The point \(e\) represents infinity in the original variable.
Write \(K=X/Y\). We denote by \(\nu(V)\) the least degree of a common
stabilizer, equivalently the least value of \(\max(\deg Y,\deg X)\) over
real polynomial columns \(u=(Y,X)^t\) with
\begin{equation}\label{eq:avoid}
 Y(e)\ne0,\qquad U_i=v_i u\ne0\quad\text{on }\E,\quad 1\le i\le p .
\end{equation}
We set \(\nu(V)=\infty\) when no such column exists. We assume
\(p\ge3\) except when discussing subfamilies.

\begin{definition}\label{def:critical}
We write \(W_V(R)\) if a holomorphic column \(u\) on \(D_R\) satisfies
\(u(\bar z)=\overline{u(z)}\) and \(v_i u\ne0\) throughout \(D_R\)
for every \(i\). Put
\[
              R_*(V)=R_*=\sup\big(\{0\}\cup\{R>0:W_V(R)\}\big).
\]
A family is \emph{critical} if \(W_V(1)\) holds and \(\nu(V)=\infty\).
A \emph{collision} at \(z\) means that
\(D_{ij}(z)=0\) for some \(i\ne j\), where
\(D_{ij}=\det\mat{d_i&n_i\\d_j&n_j}\).
\end{definition}

The forbidden direction for \(u(z)\) is the line \(\ker v_i(z)\).
At a collision two such lines agree. We impose no conditions on the
number, positions or multiplicities of collisions in \(\D\).

Write \(V_r(z)=V(rz)\). For an integer \(n\ge0\) define
\begin{equation}\label{eq:distance}
 \Delta_n(V)=\inf_{\nu(\widetilde V)\le n}
       \max_{i\le p}\sup_{z\in\E}\|\widetilde v_i(z)-v_i(z)\| .
\end{equation}
The competing rows are real rational, holomorphic and nowhere zero
as vectors on a neighborhood of \(\E\), with \(\widetilde d_i(e)\ne0\).
Only the controller degree is bounded. We define \(\nu(\widetilde V)\)
by \eqref{eq:avoid} for these rows and use the norm of the chosen
representatives.

For a distance intrinsic to the plants we use the scalar \(\nu\)-gap
\cite{Vinnicombe}. By the coprime formula in \cite[(7)--(10),
pp.~220--221]{BA}, in disk coordinates we have
\begin{equation*}\tag{\theequation a}\label{eq:gap}
 \delta_\nu(v,\widetilde v)=
 \begin{cases}
 \displaystyle\sup_{\T}
 \frac{|\det(v,\widetilde v)|}{\|v\|\|\widetilde v\|},
   &\text{if }\widetilde v v^*\ne0\text{ on }\T
      \text{ and }\wind_{\T}(\widetilde v v^*)=0,\\
 1,&\text{otherwise}.
 \end{cases}
\end{equation*}
The star denotes conjugate transpose. We write \(\Delta_n^{\rm gap}(V)\) for the infimum
of \(\max_i\delta_\nu(v_i,\widetilde v_i)\) over the same competitors
as in \eqref{eq:distance}.
On ordered \(p\)-tuples of proper real rational plants we use the
maximum of the \(p\) scalar \(\nu\)-gaps. Let \(\mathcal S\) denote
the set of such tuples admitting a common rational stabilizer.
We use \(\asymp_V\) for two-sided inequalities up to positive
constants depending only on the fixed data. For \(a\in\Z\) we count
\(\lceil\log_2(2+|a|)\rceil\) bits.

\begin{theorem}\label{thm:sharp}
The set \(\mathcal S\) is open. For distinct plants,
\[
     V\in\partial\mathcal S
          \quad\Longleftrightarrow\quad R_*=1
          \quad\Longleftrightarrow\quad V\text{ is critical}.
\]
Suppose \(V\in\partial\mathcal S\) and
\begin{equation}\label{eq:separation}
 D_{ij}(\zeta)\ne0 \qquad(\zeta\in\T,\ i\ne j).
\end{equation}
Then
\begin{equation}\label{eq:main}
 \begin{aligned}
 \Delta_n^{\rm gap}(V)&\asymp_V\Delta_n(V)\asymp_V n^{-1}
                                        &&(n\to\infty),\\
 \nu(V_r)&\asymp_V (1-r)^{-1}          &&(r\uparrow1).
 \end{aligned}
\end{equation}
For each \(r<1\) sufficiently close to one there exists an integer
polynomial column \(u_r\) satisfying \eqref{eq:avoid} for \(V_r\).
Both the degree of \(u_r\) and the bit length of each of its
coefficients are \(O_V((1-r)^{-1})\).
Every proper subfamily of \(V\) admits a simultaneous stabilizer.
\end{theorem}

In \(\mathcal S\) both distances eventually vanish. Outside its
closure both stay bounded away from zero. At a boundary point satisfying
\eqref{eq:separation}, the choice \(1-r=C_V/n\) suffices for all
large \(n\) if \(C_V\) is sufficiently large. Even independent changes
to the plants cannot reduce the required perturbation to \(o(1/n)\).

If we allow collisions on the circle, we can still bound the degree
after a loss of radius. The next theorem concerns the rows themselves
and therefore allows \(d_i(re)=0\) at a trial radius.

\begin{theorem}\label{thm:effective}
Fix the rows \(V\) and \(0<a<b<\infty\).
There is a constant \(C=C(V,a,b)\) with the following property.
Let \(a\le R\le b\), \(0<\delta\le1/2\), and \(r=R(1-\delta)\).
If \(W_V(R)\) holds, there is an integer polynomial column satisfying
\eqref{eq:avoid} for \(V_r\). Its degree and the bit length of every
coefficient are at most
\begin{equation}\label{eq:bound}
                   C\delta^{-1}\log(2/\delta).
\end{equation}
For real algebraic coefficients and endpoints, \(C\) can be computed.
Collisions on any of the circles are allowed.
\end{theorem}

For real algebraic data and prescribed positive algebraic radii \(r<R\),
a finite search either finds a column satisfying \eqref{eq:avoid} for
\(V_r\) or rules out \(W_V(R)\). Both conclusions may hold. By varying
the two radii we can approximate \(R_*\) to arbitrary accuracy within a
bounded window. Rational stabilization is equivalent to \(R_*>1\).
The general problem of deciding \(R_*=1\) for finitely encoded rational
or real algebraic inputs remains open.

\subsection{Relation to earlier work}
For bounded plant and controller orders the feasible set in
coefficient space is semialgebraic \cite[Example~4]{BB}.
For unrestricted controller order, Blondel and Gevers
\cite[Definition~4 and Theorem~9]{BG} ruled out a fixed finite
formula using only rational operations and comparisons on the inputs.
Bertilsson and Blondel \cite[Theorem~3]{BB} proved that even the
complement of the feasible set in a three-parameter family need
not be a countable union of semialgebraic sets. These results concern
real parameter spaces. An algorithm on finite algebraic encodings may
adapt its tests to the input.

For three plants in a chart without common poles, Eremenko
\cite[Theorem~1]{Eremenko} uses a cross ratio to prescribe inverse
images of \(0,1,\infty\) when there are no triple intersections.
At a common intersection there is also a
jet condition \cite[(5)]{Eremenko}.
Bergweiler and Eremenko \cite[Sections~5--6]{BE} study covering maps
with prescribed zeros and ones. For four or more plants the cross
ratios of the forbidden directions may themselves vary with \(z\).
This feature already occurs in Example~\ref{ex:family} below.
For a whole affine segment of coprime factors, Cui and Lindquist
\cite[Proposition~2]{CL} impose avoidance of the nonpositive real
axis on the ratio of the endpoint products. Here only the individual
plants in the list must be stabilized.

The semialgebraic argument in \cite[Theorem~2]{Toker} proves
divergence but leaves the rate undetermined. Corollary~\ref{cor:toker}
gives the rate for Toker's pair. For a general critical family,
the two bounds in \eqref{eq:main} depend on different features of
holomorphic solutions near \(\T\).

\subsection{Idea of the proof}
A collision inside the disk fixes the ratio of two row products
there. When each row meets another in the disk, these constraints
give compactness after normalization. If a row meets none of the
others, we can construct an open-disk solution directly. Together
these arguments identify the boundary of \(\mathcal S\).

For \eqref{eq:bound}, we first scale the whole column by a single
zero-free function to bound its norm on a circle. Each row product
then has a positive harmonic function measuring its logarithmic loss.
The sum of these functions on the circle determines how we distribute
the zeros of a finite Blaschke product. With these interpolation nodes
we can keep the error small relative to \emph{every} row product, even
where one of them is exponentially small.

For \eqref{eq:main} we lift an open-disk solution near \(\T\) to the
universal covers of the spheres with the forbidden directions removed.
We choose coordinates in which the covering domains are unit disks
over \(\T\) and vary holomorphically off \(\T\). At criticality, equality
in a Hankel norm estimate gives analytic continuation of the lift with
unimodular boundary values. A winding inequality then controls the
change in the lift caused by a small perturbation of all rows.

For a perturbation of size \(\eps\) we find a subset of an annulus
near \(\T\) on which the spherical derivative of the controller is
at least \(c/\eps\). The set has area at least \(c\eps\).
Integrating the squared derivative gives a lower bound on the degree
of the controller alone.

For the upper bound we need more room for rational approximation where
the solution goes deepest into a cusp of a punctured sphere. We gain
this room by moving the lift holomorphically. The tangential component
of the displacement shifts the centers of the excursions, so we must
choose the displacement and locate the centers together. We then vary
the accuracy of the approximation from arc to arc.

\noindent\textbf{Organization.}
Section~\ref{sec:columns} relates the two distances, identifies
\(\partial\mathcal S\) and gives two applications of \eqref{eq:main}.
Section~\ref{sec:effective} proves Theorem~\ref{thm:effective}.
Sections~\ref{sec:covers} and~\ref{sec:rigidity} establish the boundary
properties of the lifts. We estimate the distribution of cusps in
Section~\ref{sec:cusps} and prove the lower bound and the assertion on
subfamilies in Section~\ref{sec:lower}. Sections~\ref{sec:deformation}
and~\ref{sec:approximation} give the radial construction.

\noindent\textbf{Conventions and notation.}
We use Euclidean norms, natural logarithms and the spherical
derivative \(f^\#=|f'|/(1+|f|^2)\). Write \(A\lesssim B\) for
\(A\le CB\) with \(C\) independent of the varying parameters, and
\(A\asymp B\) for comparison in both directions.

Solution columns are real in the sense of conjugation symmetry.
We take winding numbers about zero on counterclockwise circles.
On \(\T\) we use chordal distance and \(dm(t)=dt/(2\pi)\) at \(e^{it}\).

\section{Coprime factors and compactness}\label{sec:columns}
In coprime coordinates one scalar denominator per plant determines
internal stability. We first explain how the winding condition in the
\(\nu\)-gap gives control of the factors throughout the disk. We then
normalize one closed-loop denominator and use interior collisions to
obtain compactness in the resulting coordinate.

\subsection{The disk model}\label{sec:model}
We use minimal scalar realizations in negative feedback, with the
same proper real rational controller in each of the separate loops.
In continuous time we use \(z=(s-1)/(s+1)\), and in discrete time
\(z=1/w\), where \(w\) is the forward shift variable. A transfer
function is stable and proper precisely when it has no poles on \(\E\).
Internal stability requires well-posedness at \(e\) and stability
of the four transfer functions
\[
  \frac{1}{1+P_iK},\quad \frac{P_i}{1+P_iK},\quad
  \frac{K}{1+P_iK},\quad \frac{P_iK}{1+P_iK}.
\]
For coprime \(X,Y\), these fractions have numerators
\(d_iY,n_iY,d_iX,n_iX\) and common denominator \(v_i u\).
At each point at least one numerator is nonzero, so a zero of \(v_i u\)
in \(\E\) is a pole of at least one transfer function. At \(e\),
well-posedness is equivalent to \(v_i(e)u(e)\ne0\) because
\(d_i(e)Y(e)\ne0\). Thus we obtain \eqref{eq:avoid}.

For an arbitrary column satisfying \eqref{eq:avoid}, any common
factor of \(Y,X\) is zero-free on \(\E\) and can be canceled.
Both changes of variable preserve the degree of the reduced rational
map, which for a proper scalar controller is its McMillan degree.

The integer size estimates also apply in the original variables. For
a pair of degree at most \(n\), the substitution \(z=1/w\) followed by
multiplication by \(w^n\) reverses the padded coefficient lists.
In continuous time each \(z^j\) becomes \((s-1)^j(s+1)^{n-j}\)
after clearing \((s+1)^n\). Thus the maximum coefficient modulus
grows by at most a factor \((n+1)2^n\), at a cost of \(O(n+1)\)
additional bits. These estimates concern a representation of the
controller, without requiring the integer pair to be reduced.

\subsection{The two distances to bounded-degree stabilization}\label{sec:gap}
The value of \(\delta_\nu\) in \eqref{eq:gap} is independent of the chosen coprime
rows. Two representatives differ by a scalar holomorphic and zero-free
near \(\E\), so neither the quotient of moduli nor the winding test
changes. To recover the normalized factors of \cite[(7)--(10)]{BA},
clear denominators and divide the polynomial row by a polynomial \(g\)
zero-free on \(\E\) with \(|g|^2=|d|^2+|n|^2\) on \(\T\).
Such a \(g\) exists by factoring the positive Laurent polynomial on
the right into reciprocal pairs and taking the exterior roots, with
a positive normalization.

Fix the polynomial row \(v=(d,n)\) and choose a polynomial column
\(c\) with \(v c=1\).
If \(\|\widetilde v-v\|_{\E}\) is small, then
\(\widetilde v v^*/\|v\|^2\) is uniformly close to one on \(\T\).
Thus \(\delta_\nu(v,\widetilde v)\lesssim_v
\|\widetilde v-v\|_{\E}\).
Conversely, suppose \(\delta_\nu(v,\widetilde v)=\eps\) is small.
The projection of \(\widetilde v\) onto \(v\) has coefficient
\(\lambda=\widetilde v v^*/\|v\|^2\) on \(\T\). To rescale the row
throughout the disk, we use the holomorphic function \(A=\widetilde v c\)
near \(\E\). The orthogonal component has norm
\(|\det\mat{v\\\widetilde v}|/\|v\|\), so on \(\T\)
\[
 \|\widetilde v-\lambda v\|\le\eps\|\widetilde v\|,\qquad
 |\lambda|\|v\|\ge(1-\eps^2)^{1/2}\|\widetilde v\|.
\]
Since \(vc=1\),
\(|A/\lambda-1|=|(\widetilde v-\lambda v)c/\lambda|\lesssim_v\eps\).
Thus \(A\) and \(\lambda\) have the same winding number, zero by the
gap condition. By the argument principle \(A\) has no zeros on \(\E\).
The row \(\widehat v=\widetilde v/A\) represents the same plant, with
\[
 \|\widehat v-v\|_{\E}=\|\widehat v-v\|_{\T}\lesssim_v\eps
\]
by the maximum principle and the two projection estimates.
Rescaling each row in this way multiplies its product by a zero-free
factor. The same controller therefore works without any change of
degree. As soon as either distance in \eqref{eq:main} tends to zero,
the two are comparable, so it suffices to estimate \(\Delta_n(V)\).

\subsection{Holomorphic solutions and a scalar coordinate}\label{sec:strict}
Call a column \emph{strict at radius \(R\)} if it is real and
holomorphic near \(\overline{D_R}\) and every \(v_i u\) is zero-free
there. Each \(|v_i u|\) then has a positive minimum on the closed
disk. Thus a sufficiently long Taylor section of the column is still
strict. At radius one we may also perturb the first component by a
small real constant to ensure \(Y(e)\ne0\), then approximate the
coefficients by rationals while preserving both conditions.

Consequently \(\nu(V)<\infty\) is equivalent to the existence of a
strict column at radius one. Such a column works on a slightly larger
disk. Conversely, if \(R_*>1\), a solution on any feasible disk of
radius greater than one is strict at radius one. The same approximation
argument applies to the row conditions after dilation.

To parametrize solutions, choose polynomial columns \(c_i\) with
\(v_i c_i=1\) and write \(b_i=(-n_i,d_i)^t\). Dividing by \(v_1u\)
and retaining the name \(u\) for the normalized column, we obtain
\begin{equation}\label{eq:coordinate}
 u=c_1+b_1 f,\qquad
 v_j u=v_j c_1+D_{1j} f,\qquad f=\det(c_1,u).
\end{equation}
Indeed \(\det(c_1,b_1)=1\).
In the \(f\)-coordinate the excluded directions are \(\infty\)
and, wherever \(D_{1j}\ne0\),
\begin{equation}\label{eq:targets}
                     s_j=-v_j c_1/D_{1j}\qquad (2\le j\le p).
\end{equation}
We continue to use the row products at collisions.

\subsection{Bounds from an interior collision}
We say that a row has a \emph{partner} in a disk if it collides there
with some other row. For an open-disk solution let \(\sigma_i\) be the sign of
\(U_i(0)\). These signs persist on the real diameter. We keep them
fixed in Section~\ref{sec:effective} to obtain bounds uniform in the
radius. For an index \(j\) without a partner in \(D_q\) we distinguish the possibility
\begin{equation}\label{eq:edge}
 \text{there is }\lambda\in\{1,-1\}\text{ with }
 \sigma_i v_i(0)\lambda b_j(0)>0\quad(i\ne j).
\end{equation}
Geometrically, \eqref{eq:edge} means that a boundary ray of the
cone of prescribed signs at zero lies in \(\ker v_j(0)\).

We use a disk estimate throughout. If \(F\) is holomorphic on the
disk of center \(z\) and radius \(d\) and omits \(0,1\), then
\begin{equation}\label{eq:landau}
 |F'(z)|\le (2/d)|F(z)|\big(5+|\log |F(z)||\big).
\end{equation}
This is the disk specialization of \cite[Proposition~2 and (4)]{Chirka},
with the hyperbolic density \(2/(1-|z|^2)\) on \(\D\).

\begin{lemma}\label{lem:anchor}
Suppose a pair of rows collides in \(D_q\) and every unpaired row
there fails \eqref{eq:edge}. Number the colliding pair
\(1,2\), changing all signs if necessary so that \(\sigma_1=1\).
For solutions on \(D_q\) with these signs and \(v_1u=1\), both
\(\|u\|\) and all \(|U_i|^{-1}\) are bounded on each specified
compact subdisk, effectively for algebraic data and radii.

If every row has a partner in \(D_q\), the bounds on a fixed compact
subdisk hold uniformly for sufficiently small uniform holomorphic
perturbations of the rows on \(D_q\), without fixing signs.
\end{lemma}

\begin{proof}
\textbf{Step 1. An upper bound for the column.}
Choose \(0<r<\rho<q\) so that \(D_r\) contains the specified compact
subdisk and at least one collision of each pair that meets in \(D_q\).
We can take \(|z|=\rho\) free of collisions. At a point
\(a_{12}\in D_r\) where \(v_2=\gamma v_1\), the normalization gives
\(U_2(a_{12})=\gamma\ne0\). Near the circle \(|z|=\rho\),
\[
 F=\frac{D_{13}U_2}{D_{23}},\qquad
 1-F=-\frac{D_{12}U_3}{D_{23}}
\]
are both holomorphic and nonzero. The value \(\log|\gamma|\) of the
harmonic function \(\log|U_2|\) lies between its minimum and maximum
on the circle. At some point of the circle we therefore have
\(\log|U_2|=\log|\gamma|\), and hence a bound for \(|\log|F||\)
depending only on the data. Starting at that point, we integrate
the estimate from \eqref{eq:landau}, with a common disk radius \(d>0\),
\[
  |(\log|F(\rho e^{it})|)'|\le
  (2\rho/d)\big(5+|\log|F(\rho e^{it})||\big)
\]
over angular intervals of length at most \(\pi\). This bounds
\(|\log|F||\), and hence \(|U_2|\), on the whole circle. There
\(D_{12}\ne0\), so we can solve the first two row equations for \(u\).
The maximum principle now bounds \(u\) and every \(U_i\) on
\(\overline{D_\rho}\).

\noindent\textbf{Step 2. Lower bounds for the products.}
Let \(M>1\) exceed these bounds. The positive harmonic
functions \(H_i=\log(M/|U_i|)\) have Harnack ratio at most
\(((\rho+r)/(\rho-r))^2\) on \(D_r\).
For any pair \(i,j\) meeting in \(D_r\), choose an ordinary point
of \(D_r\) where \(D_{ij}\ne0\). Since \(v_1u=1\),
\(\max(|U_i|,|U_j|)\) there has a positive lower bound from the
inverse two-row matrix. One of \(H_i,H_j\) is bounded there.
At a collision \(a\in D_r\) with \(v_j(a)=\gamma v_i(a)\),
\[
               H_i(a)-H_j(a)=\log|\gamma|.
\]
Harnack's inequality bounds one of \(H_i,H_j\) at \(a\).
The identity bounds the other there. A second application of
Harnack's inequality bounds both on \(D_r\).

For an unpaired row \(i\), we instead seek a lower bound for
\(|U_i(0)|\). We minimize \(\sigma_i v_i(0)x\) on
\[
 \{x\in\R^2:v_1(0)x=1,\ \sigma_j v_j(0)x\ge0\ \text{for all }j\}.
\]
If this polyhedron is empty there is no solution. Otherwise the
objective is nonnegative and attains its minimum. A minimizer of
value zero would be a nonzero multiple of \(b_i(0)\). Since \(i\)
has no partner at zero, all other inequalities would be strict,
giving \eqref{eq:edge}. Thus the minimum is positive. It bounds
\(|U_i(0)|\) from below, and we can again apply Harnack's inequality
to \(H_i\).

\noindent\textbf{Step 3. Effective bounds and uniformity.}
For algebraic data we can choose the circles, distances and bounds
by root isolation, real algebraic comparisons and outward estimates
for elementary functions.

Suppose now that every row has a partner. The preceding estimates
then use no prescribed signs. Around the distinct chosen collision
points take disjoint small disks in \(D_r\) with boundaries free of
collisions. For each pair assigned to a disk, Rouch\'e's theorem
applied to its determinant gives a collision in that disk after a
small perturbation. Different pairs may now meet at different points.
A component nonzero at the original collision gives uniform upper and
positive lower bounds on the modulus of each proportionality factor.
We can keep the ordinary points and the collision-free neighborhood
of the circle fixed throughout. This gives the asserted uniformity.
\end{proof}

Every row of a critical family satisfying \eqref{eq:separation} has
a partner in \(\D\). Otherwise some \(j\) has none in \(\D\), and
by \eqref{eq:separation} none on \(\T\). Then \(v_i b_j\) is
zero-free on \(\E\) for \(i\ne j\), so \(b_j+\eps c_j\) would be
strict for small \(\eps>0\), with \(j\)-th product \(\eps\).

\begin{corollary}\label{cor:normal}
Suppose every row of \(V\) has a partner in \(\D\).
Let \(V^{(j)}\) be real holomorphic rows near \(\E\) converging
uniformly there to \(V\). If \(u_j\) is a solution on \(\D\) for
\(V^{(j)}\) with \(v_1^{(j)}u_j=1\), then a subsequence of \(u_j\)
converges locally uniformly to a solution \(u\) for \(V\) with
\(v_1u=1\).
\end{corollary}
\begin{proof}
Lemma~\ref{lem:anchor} gives local bounds on the columns and all
reciprocal products. The former give a locally uniformly convergent
subsequence, the latter a limit with no vanishing product. The limit
inherits the normalization and conjugation symmetry.
\end{proof}

\subsection{The boundary of the stabilizable set}
We prove the equivalences in Theorem~\ref{thm:sharp} without any
assumption on collisions on \(\T\). A fixed stabilizing column
continues to work for all sufficiently small uniform changes of the
rows, by the positive minima in \eqref{eq:avoid}. By Section~\ref{sec:gap}, \(\mathcal S\) is open in the
\(\nu\)-gap metric as well.

Suppose \(R_*\ge1\). For every \(0<r<1\) there is a feasible
radius larger than \(r\), so \(V_r\) admits a strict column.
For \(r\) sufficiently close to one its plants are also proper.
Since \(V_r\to V\) uniformly on \(\E\), we have
\(V\in\overline{\mathcal S}\).

Conversely, suppose \(V\in\overline{\mathcal S}\). To prove
\(W_V(1)\), first suppose every row has a partner in \(\D\).
The comparison of factors gives stabilizable families whose rows
converge uniformly to \(V\) on \(\E\). Dividing their stabilizing
columns by the first product, we obtain a solution in the limit
by Corollary~\ref{cor:normal}.

If some \(j\) is unpaired in \(\D\), we can construct a solution
directly. Set
\[
          h=\eps\prod_{i\ne j}v_i b_j,\qquad u=b_j+h c_j .
\]
Then \(v_j u=h\) has no zero in \(\D\). For \(i\ne j\),
\[
       v_i u=(v_i b_j)
           \left(1+\eps(v_i c_j)\prod_{k\ne i,j} v_k b_j\right)
\]
has no zero in \(\D\) for small \(\eps>0\), since the factor in
parentheses is uniformly close to one on \(\E\). Thus \(W_V(1)\)
holds in both cases. It implies \(R_*\ge1\), and \(V\in\mathcal S\)
is equivalent to \(R_*>1\). This proves the boundary characterization.

A collision on \(\T\) can invalidate the lower bound in
\eqref{eq:main}. In continuous time take
\[
       v_1=(1,0),\qquad v_2=(z,z^2-1),\qquad v_3=2v_1+v_2 .
\]
A stabilizing controller would be stable by the first row.
The real function \(z+(z^2-1)K(z)\) would then take opposite signs
at \(-1\) and \(1\), contradicting avoidance for the second row.
Yet for every \(0<r<1\), the constant \(K=-2/(1-r^2)\) stabilizes
\(V_r\), since
\[
      \Rea\left(rz+2\frac{1-r^2z^2}{1-r^2}\right)\ge 2-r
                                           \qquad (z\in\E).
\]
With \(Y=1\) the third product is the second plus \(2\).
Letting \(r\uparrow1\) gives \(V\in\partial\mathcal S\) and
\(\Delta_0^{\rm gap}(V)=\Delta_0(V)=0\).

\subsection{Two applications of the degree estimate}
Consider the pair in the proof of \cite[Theorem~9]{BG}.
Toker \cite[Theorem~2]{Toker} proved divergence of the minimum
degree as the parameter decreases to the threshold. We determine
the rate by relating the parameter to radial contraction.

\begin{corollary}\label{cor:toker}
For \(0<\beta<1\) use continuous-time disk coordinates and put
\[
 V^\beta=\big((1,0),(z-\beta,z^2),(z+\beta,z^2)\big),
 \qquad m(\beta)=\nu(V^\beta).
\]
Thus \(m(\beta)\) is the least degree of a proper stable real rational
controller stabilizing both \(z^2/(z-\beta)\) and \(z^2/(z+\beta)\),
with value \(\infty\) if none exists.
With \(\beta_*=4\pi^2/\Gamma(1/4)^4\), we have
\[
             m(\beta)\asymp(\beta-\beta_*)^{-1}
                       \qquad(\beta\downarrow\beta_*).
\]
\end{corollary}

\begin{proof}
\textbf{Step 1. The critical parameter.}
We first study the holomorphic condition \(W_{V^\beta}(R)\).
The zero plant requires \(Y\ne0\) on \(D_R\), so we can normalize
the column to \((1,k)^t\) with \(k\) real holomorphic there.
The other products are \(g\pm\beta\), where \(g=z+z^2 k\).
Thus \(W_{V^\beta}(R)\) is equivalent to the existence of a
conjugation-symmetric holomorphic map
\[
 F=\frac{g+\beta}{g-\beta}:D_R\longrightarrow\C\setminus\{0,1\},
 \qquad F(0)=-1,\quad F'(0)=-2/\beta .
\]
In one direction \(g(0)=0\) and \(g'(0)=1\) give the prescribed
value and derivative of \(F\). Conversely,
\(g=\beta(F+1)/(F-1)\) omits \(\pm\beta\) and has \(g(0)=0\),
\(g'(0)=1\), so \(k=(g-z)/z^2\) extends holomorphically across zero.

The density at \(-1\) for the metric of curvature \(-1\) on this
twice-punctured plane is \(\beta_*\)
\cite[p.~5, preceding (4)]{Chirka}. Normalize the universal disk
cover to take zero to \(-1\) with negative real derivative.
By invariance of the hyperbolic metric this derivative is
\(-2/\beta_*\). Uniqueness of the normalized cover gives conjugation
symmetry, so \(W_{V^{\beta_*}}(1)\) holds. Conversely, Schwarz--Pick
on \(D_R\) gives \(\beta_*|F'(0)|\le2/R\). At \(\beta=\beta_*\)
this requires \(R\le1\). Hence \(R_*(V^{\beta_*})=1\), and
Section~\ref{sec:strict} excludes a rational stabilizer.
All collisions are at zero.

\noindent\textbf{Step 2. The degree above the threshold.}
Let \(\beta_*<\beta<1\) and \(r=\beta_*/\beta\).
Dividing the last two rows of \((V^{\beta_*})_r\) by \(r\) gives
\((z\pm\beta,r z^2)\). Thus \(K\mapsto rK\) is a degree-preserving
bijection between the proper real rational stabilizers of
\((V^{\beta_*})_r\) and those of \(V^\beta\).
Both families include the zero plant.
Consequently \eqref{eq:main} gives
\(m(\beta)=\nu((V^{\beta_*})_r)\asymp(1-r)^{-1}\),
and \(1-r=(\beta-\beta_*)/\beta\).
\end{proof}

For a larger family the supremum \(R_*\) may be unknown in closed
form. In the next example all interior collisions occur at one point,
yet for \(p\ge4\) a cross ratio varies with \(z\).

\begin{example}\label{ex:family}
For \(p\ge3\), take
\[
       v_j=(1+\beta_j(z)z,z),\qquad
       \beta_j=j-1 \quad (1\le j\le p),
\]
with the single change \(\beta_p=p-1+z/100\) when \(p\ge4\).
The first row gives \(Y+zX=1\) after normalization. Thus \(W_V(R)\)
amounts to finding a real holomorphic \(F=zY\) on \(D_R\) with
\[
       F(0)=0,\quad F'(0)=1,\qquad 1+\beta_j F\ne0\quad(2\le j\le p).
\]
Conversely \(Y=F/z\) and \(X=(1-Y)/z\) are holomorphic.
The choice \(F=z\) works for \(R=1/(2p)\).
The conditions for \(j=2,3\) imply that \(G=2(F+1)\) omits \(0,1\), and
\(G(0)=G'(0)=2\). By \eqref{eq:landau},
\(R_*\le 2(5+\log 2)<12\).

Here \(D_{ij}=z^2(\beta_i-\beta_j)\), so the only collision in
\(\{|z|<12\}\) is at zero. Thus \(V_{R_*}\) has proper plants and satisfies \eqref{eq:separation}.
By scaling, \(R_*(V_{R_*})=1\), so \(V_{R_*}\) is critical by
Theorem~\ref{thm:sharp}. For \(p\ge4\) the cross ratio of
the directions of rows \(1,2,3,p\) is a nonconstant fractional linear
function of \(\beta_p\), since subtracting \(1/z\) from the ratios
\(d_j/n_j\) gives the \(\beta_j\). In particular
\(\nu(V_R)\asymp_p (R_*-R)^{-1}\) as \(R\uparrow R_*\).
\end{example}

\section{Rational controllers after a loss of radius}\label{sec:effective}
We first prove Theorem~\ref{thm:effective}. The main issue is that a
holomorphic column of moderate size can have a row product exponentially
close to zero. We estimate the distribution of the small values and
use the same interpolation nodes for both components of the column.

\subsection{Uniform bounds at the origin}
We divide the range of radii into finitely many intervals. On each
we either construct a column of bounded degree or use
Lemma~\ref{lem:anchor} to bound the data at zero. A row with no partner
in \(D_q\) may first meet another row on \(|z|=q\).
For any solution on a larger disk, the signs \(\sigma_i\) at zero
must also be attainable at both real endpoints, so we require
\begin{equation}\label{eq:endpoints}
 \forall x\in\{-q,q\}\quad\exists c_x\in\R^2\quad
 \forall i\in\{1,\ldots,p\},\qquad \sigma_i v_i(x)c_x>0.
\end{equation}

\begin{lemma}\label{lem:edge}
Suppose \(j\) has no partner in \(D_q\), and
\eqref{eq:edge} and \eqref{eq:endpoints} hold. There is a strict
column at radius \(q\) with the given signs.
\end{lemma}

\begin{proof}
After rescaling to \(q=1\), we seek \(u=\lambda b_j+h c_j\).
Its product with \(v_j\) is \(h\), which we choose zero-free and of
sign \(\sigma_j\) on the real diameter. For \(i\ne j\), \(v_i b_j\)
has no zeros in \(\D\). Thus if \(h\) is uniformly small, cancellation
can occur only near the finite set \(Z\subset\T\) of collisions with
row \(j\). We first locate the possible scales of cancellation, then
choose the phase of \(h\) to rule it out.

\noindent\textbf{Step 1. The scales at a collision.} Near \(a\in Z\), put \(t_a=1-\bar a z\).
For each row meeting \(j\) there, \(v_i(a)c_j(a)\ne0\), and the
values to be avoided by \(h\) are
\begin{equation}\label{eq:edgepower}
 -\lambda\,\frac{v_i b_j}{v_i c_j}
      =c_{ai}\,t_a^{m_{ai}}\big(1+O(t_a)\big),\qquad c_{ai}\ne0,\quad m_{ai}\ge1 .
\end{equation}
At a real \(a\), all the \(c_{ai}\) have sign \(-\sigma_j\).
Indeed \(\lambda v_i b_j\) has sign \(\sigma_i\) up to the endpoint
from within, and the proportionality factor \(v_i(a)c_j(a)\) has
sign \(\sigma_i\sigma_j\) by \eqref{eq:endpoints}.

Choose angles \(\theta_a\) different modulo \(2\pi\) from all
\(\arg c_{ai}\), taking \(\theta_a=\arg\sigma_j\) at real points
and conjugate choices elsewhere. Fix \(0<\alpha<1\) so small that
each angular gap exceeds \(\alpha\pi/2\).
To locate a possible cancellation for a small parameter \(e^{-L}\),
we measure distance on the scale \(y=-L^{-1}\log|t_a|\).
At a given \(a\), suppress its index and order the distinct exponents
as \(m_1>\cdots>m_s\). Put
\[
 p_k=m_k-m_{k+1}\ (k<s),\qquad p_s=m_s-\alpha .
\]
We choose \(0=d_0<d_1<\cdots<d_s\) successively so that
\[
 G(y)=1+\sum_{k=1}^s p_k\min(y,d_k)
\]
meets each line \(m_k y\) exactly once, in \((d_{k-1},d_k)\).
We start with \(G(0)=1\). At stage \(k\), the graph starts above
\(m_k y\) and has slope \(m_k-\alpha\) until the next breakpoint.
We place \(d_k\) just beyond the crossing, while the graph is still
above \(m_{k+1}y\) if \(k<s\). This is possible because the crossing
occurs at positive \(y\). All later slopes are smaller, so the graph
cannot meet \(m_k y\) again.

\noindent\textbf{Step 2. A single function with the prescribed phases.}
Restore the index \(a\) and choose equal scales at conjugate points.
By polynomial interpolation there is a real polynomial \(P\) such that
the argument of
\[
 \sigma_j e^{P(a)}
       \prod_{b\in Z\setminus\{a\}}t_b(a)^{\sum_k p_{bk}}
\]
is \(\theta_a\) at each \(a\in Z\). Here and below we take powers
using the logarithm in the right half-plane. We prescribe \(\Ima P(a)\)
modulo \(2\pi\) at one point of each nonreal pair and use conjugate
values at the other. At real points the product of the powers is
positive, so we can take \(P(a)=0\). For \(L>0\) set
\[
 h_L(z)=\sigma_j e^{-L+P(z)}
             \prod_{a\in Z}\prod_k (t_a+e^{-Ld_{ak}})^{p_{ak}} .
\]
These functions are real, holomorphic and zero-free near \(\E\),
and tend uniformly to zero on \(\E\).

\noindent\textbf{Step 3. Exclusion of cancellation.}
Take \(h=h_L\). If some product with \(i\ne j\) vanishes on \(\E\)
for arbitrarily large \(L\), we can fix \(i\) and pass to a sequence
of zeros tending to an \(a\in Z\) with \(v_i(a)b_j(a)=0\).
At each zero \(t_a\ne0\), so \(y=-L^{-1}\log|t_a|\) is finite and
eventually positive. Since \(\Rea t_a\ge0\),
\(|t_a+e^{-Ld_{a\ell}}|\asymp\max(|t_a|,e^{-Ld_{a\ell}})\).
Comparing logarithms of moduli in \eqref{eq:edgepower} now gives
\(G(y)-m_k y=O(1/L)\) for the relevant exponent \(m_k\).
As \(G\) is eventually constant, \(y\) stays bounded and hence tends
to the unique crossing in \((d_{k-1},d_k)\). At that scale,
\[
 (t_a+e^{-Ld_{a\ell}})^{p_{a\ell}}\sim
 \begin{cases}
 e^{-Ld_{a\ell}p_{a\ell}},&\ell<k,\\
 t_a^{p_{a\ell}},&\ell\ge k .
 \end{cases}
\]
Since \(\sum_{\ell\ge k}p_{a\ell}=m_k-\alpha\), the argument of
\(h_L/t_a^{m_k}\) equals \(\theta_a-\alpha\arg t_a+o(1)\) modulo \(2\pi\).
Since \(|\arg t_a|\le\pi/2\), the angular gap from \(\arg c_{ai}\)
rules out equality for large \(L\). At zero \(h_L\) has sign
\(\sigma_j\), and its smallness preserves the other signs by
\eqref{eq:edge}.
\end{proof}

By Section~\ref{sec:strict} we can approximate the strict column of
Lemma~\ref{lem:edge} by a polynomial column with rational coefficients,
preserving strictness at \(q\) and the signs at zero. By compactness
this column is strict at some rational \(q'>q\).
For algebraic data we can thus find such a pair by enumerating
columns \(u\) and radii \(q'\), testing
\(\sigma_i v_i(0)u(0)>0\) and the absence of zeros of each
\(v_i u\) on \(\overline{D_{q'}}\) by real algebraic arithmetic.

\begin{proposition}\label{prop:reduction}
Fix \(V,a,b\) as in Theorem~\ref{thm:effective}.
There is \(C=C(V,a,b)\ge1\), computable for algebraic data, with
the following property. For every \(R\in[a,b]\) and every sign vector
\(\sigma\) realized at zero by a solution of \(W_V(R)\), at least
one of the following holds. In either alternative the column \(u\)
satisfies \(\sigma_i v_i(0)u(0)>0\) for all \(i\).

\emph{(i)} For every \(0<\delta\le1/2\) there is an integer polynomial
column \(u\) satisfying \eqref{eq:avoid} for \(V_{R(1-\delta)}\).
Its degree is at most \(C\), and each coefficient has bit length
at most \(C\log(2/\delta)\).

\emph{(ii)} There is a real holomorphic solution \(u\) for \(V\)
on \(D_R\) with
\begin{equation}\label{eq:anchor}
       \|u(0)\|\le C,\qquad |v_i(0)u(0)|\ge C^{-1}\quad(1\le i\le p).
\end{equation}
\end{proposition}

\begin{proof}
Partition \((a/2,b]\) at the collision moduli in that interval.
Fix \(R\) in one of the intervals \(q<R\le Q\) and a sign vector
realized by a solution on \(D_R\). Then
\[
      \exists c\in\R^2\quad \sigma_i v_i(0)c>0\quad(1\le i\le p)
\]
and \eqref{eq:endpoints} hold because \(0,\pm q\in D_R\).
The two cases depend on the rows without a partner in \(D_Q\).

\noindent\textbf{Case 1.} Some \(j\) without a partner in \(D_Q\)
satisfies \eqref{eq:edge}. For any \(0<\delta\le1/2\), let
\(r=R(1-\delta)\).
For \(i\ne j\), every root of \(v_i b_j\) has modulus at least \(Q\),
hence distance at least \(Q\delta\) from \(\overline{D_r}\).
By factorization, \(|v_i b_j|\ge c_0\delta^M\) there for a fixed
\(c_0>0\) and integer \(M\ge1\). For small fixed \(c'>0\) the column
\[
             u=\lambda b_j+\sigma_j c'\delta^M c_j
\]
has the prescribed signs and \(\min_i|v_i u|\ge c''\delta^M\)
on \(\overline{D_r}\), since the \(v_i c_j\) are uniformly bounded.
The degree and coefficients of \(u(rz)\) are uniformly bounded.
We round its coefficients to a dyadic grid of mesh \(2^{-m}\),
allowing one extra mesh unit in the constant term of \(Y\) if needed
to ensure \(Y(e)\ne0\). The row products on \(\E\) change by
\(O(2^{-m})\), which we can keep below \(c''\delta^M/2\) with
\(m=O(\log(2/\delta))\). Multiplying by \(2^m\) gives the required
integer column for \(V_r\).

\noindent\textbf{Case 2.} Every unpaired row in \(D_Q\) fails
\eqref{eq:edge}. To apply Lemma~\ref{lem:anchor},
we look for \(s<R\) such that every unpaired row
in \(D_s\) fails \eqref{eq:edge}. Some pair must then meet in \(D_s\).
Otherwise the kernel lines at zero would be distinct, and the
nonempty open cone of prescribed signs would have a boundary ray on
one of them, giving \eqref{eq:edge}.

If every unpaired row in \(D_q\) fails \eqref{eq:edge}, we take
\(s=q\). Otherwise Lemma~\ref{lem:edge} and the approximation
following it give a fixed polynomial column with the prescribed
signs, strict at some \(q'\in(q,Q)\).
When \(R\le q'\), the uniform positive minimum on
\(\overline{D_{q'}}\) allows the rounding argument of Case 1 for
every \(0<\delta\le1/2\). This already gives the integer column for
\(V_{R(1-\delta)}\). When \(R>q'\), we take \(s=q'\). Exactly the
same pairs meet in \(D_s\) as in \(D_Q\), since there are no
collision moduli in \((q,Q)\).

For either choice of \(s\), let \(v_k\) be the first row of
a colliding pair in \(D_s\). Choose a solution \(u_0\) on \(D_R\) with
the given signs at zero. Then \(u=\sigma_k u_0/(v_k u_0)\) is defined
on all of \(D_R\). Its multiplier is positive at zero, so it preserves
the signs. Since \(v_k(\sigma_k u)=1\) and a simultaneous sign reversal
in \eqref{eq:edge} merely reverses \(\lambda\), Lemma~\ref{lem:anchor}
applies to \(\sigma_k u\) on \(D_s\). We use this smaller disk only
to deduce \eqref{eq:anchor} for \(u\).

Only finitely many intervals and sign choices occur, so the bounds
are uniform. For algebraic data we compute bounds for every interval and sign
choice passing the origin and endpoint tests. The search for \(q'\)
is needed only under the hypotheses of Lemma~\ref{lem:edge}, all
decidable by algebraic comparisons. We can therefore compute \(C\)
without testing \(W_V(R)\).
\end{proof}

\subsection{A common scalar and logarithmic estimates}
In the holomorphic alternative of Proposition~\ref{prop:reduction}
we have \eqref{eq:anchor}. We rescale by \(z\mapsto Rz\) and use
\(v_i,u,U_i\) for the data on \(\D\) until we return to the original
rows. All bounds are uniform for \(a\le R\le b\). Let \(M>1\) exceed all row norms on
\(\E\). The nonnegative functions
\[
             L_i=\log\frac{M\|u\|}{|U_i|}
\]
are independent of any common zero-free multiplier of the column.
We bound their harmonic majorants on selected circles.
Write \(\mathcal P_s L\) for the Poisson extension of the trace of
\(L\) on \(|z|=s\).

\begin{lemma}\label{lem:log}
For every \(0<d\le1/2\) there is \(s\in[1-d,1-d/2]\) for which
\begin{equation}\label{eq:excess}
  0\le \mathcal P_s L_i(z)-L_i(z)\le C\log(2/d)
                         \qquad(|z|<s,\ 1\le i\le p).
\end{equation}
Moreover \(L_i(z)\le C/(1-|z|)\) on \(\D\).
\end{lemma}

\begin{proof}
We estimate the Laplacian of a logarithmic norm, compare norms on
a good circle, and then apply Harnack's inequality at successive radii.

\noindent\textbf{Step 1. A projective derivative bound.}
Divide \((D_{23},D_{31},D_{12})\) by its polynomial greatest common
divisor before rescaling and denote the rescaled quotient by
\((A_1,A_2,A_3)\). The functions \(B_i=A_i U_i\) have no common zero
and \(B_1+B_2+B_3=0\). The meromorphic function \(F=-B_2/B_1\)
can take \(0,1,\infty\) only at the roots of \(A_1 A_2 A_3\).
At a given root at most one of the three values is possible.
We claim
\begin{equation}\label{eq:spherical}
                         F^\#(z)\lesssim (1-|z|)^{-1}.
\end{equation}
The distinct roots have a uniform positive separation, since the
polynomials were rescaled together. Take \(\gamma>0\) so small that
\(10\gamma<1\) and a disk of radius \(8\gamma\) contains at most
one distinct root. Put \(h=\gamma(1-|z|)\).
If \(D(z,h)=\{w:|w-z|<h\}\) contains no root, \eqref{eq:landau}
gives \eqref{eq:spherical}, since
\(x(5+|\log x|)/(1+x^2)\le 5/2+\exp(-1)<3\) for \(x>0\).

Otherwise let \(z_0\) be the root. By a fractional linear permutation
of the three values, send the exceptional value to zero and denote
the resulting function by \(g\). On \(D(z_0,6h)\) it is holomorphic
and omits \(1\), with its only zero at \(z_0\). Since \(\log|1-g|\)
is harmonic and vanishes at \(z_0\), it vanishes somewhere on
\(|w-z_0|=3h\). On disks of radius \(h\) centered on that circle,
\(1-g\) omits both \(0\) and \(1\). Integrating the bound from
\eqref{eq:landau} along the circle gives
\(|\log|1-g||\le 5(e^{6\pi}-1)\) there. The maximum principle and
Cauchy's estimate now give \(|g'(z)|\lesssim1/h\).
The inverse permutation has bounded spherical derivative norm, since
it is a composition of inversion, a spherical isometry, and
\(u\mapsto1-u\), whose spherical derivative norm is at most three.

\noindent\textbf{Step 2. Harmonic majorants.}
For \(\phi=\log\|(B_1,B_2,B_3)\|\) we have
\[
                0\le\Delta\phi\lesssim (F^\#)^2 .
\]
Indeed where \(B_1\ne0\) we have
\[
 \phi=\log|B_1|+\tfrac12\log Q,\qquad
 Q=1+|F|^2+|1-F|^2,\qquad
 \Delta\phi=6|F'|^2/Q^2 .
\]
The bound extends across the isolated poles by continuity.
By \eqref{eq:spherical} and
\(\Delta[-\log(1-|z|^2)]=4/(1-|z|^2)^2\), the function
\(\phi-C[-\log(1-|z|^2)]\) is superharmonic for large \(C\).
Comparing it with its harmonic extension from \(|z|=s\) gives
\[
              \mathcal P_s\phi-\phi\le C\log(1/(1-s^2)).
\]
If \(D_{12}A_1A_2\) has degree \(N_0\), choose
\(s\in[1-d,1-d/2]\) at distance at least \(d/(8N_0+8)\) from the
modulus of every root. The excluded intervals have total length
less than \(d/4\). On this circle we have
\[
 u=\mat{v_1\\v_2}^{-1}\mat{B_1/A_1\\B_2/A_2},
 \qquad \log\|u\|\le\phi+C\log(2/d),
\]
since the three polynomials have lower bounds by fixed powers of
\(d\) times positive constants. Everywhere \(\phi\le\log\|u\|+C\).
Since \(\log|U_i|\) is harmonic, the difference in \eqref{eq:excess}
is precisely \(\mathcal P_s\log\|u\|-\log\|u\|\). It is nonnegative
by subharmonicity. For the upper bound we use the comparison with
\(\phi\) on the circle in the first term and the reverse comparison
at the interior point in the second.

\noindent\textbf{Step 3. Growth towards the circle.}
With \(d=1/8\), \eqref{eq:anchor} and \eqref{eq:excess} bound
\(\mathcal P_s L_i\) at zero. Harnack's inequality then bounds this
majorant, and hence \(L_i\), on \(|z|\le3/4\).
For \(0<t\le1/4\), we use \eqref{eq:excess} with \(d=t^2\).
Applying Harnack's inequality to the majorant at
\(r=1-t,\ r'=1-2t\) along a radius of \(D_s\) gives
\[
 L_i(r\zeta)
 \le \frac{(s+r)(s-r')}{(s-r)(s+r')}
           \big(L_i(r'\zeta)+C\log(2/t)\big),\qquad \zeta\in\T .
\]
The fraction decreases with \(s\). At \(s=1-t^2\) it is at most
\(2(1+4t)\), since after clearing denominators the difference has
numerator \(t^2(1-t)(12-17t-8t^2)>0\).
We multiply by \(t\) and iterate at \(t,2t,4t,\ldots\) until we reach
the compact subdisk. Over the indices with \(2^jt\le1/4\),
\[
 \prod_j(1+4\cdot 2^jt)\le \exp(2),\qquad
 \sum_j2^jt\log(2/(2^jt))
   \le \tfrac14\sum_{k\ge0}2^{-k}(\log16+k\log2).
\]
Thus both the accumulated factor and the sum of the error terms
are bounded. This bounds \(tL_i((1-t)\zeta)\) uniformly.
\end{proof}

We no longer need the sign vector and use \(\sigma\) for a scalar
radius. Take \(d=\delta/2\) in Lemma~\ref{lem:log} and set
\(\sigma=(1-\delta)/s\), \(L=\log(2/\delta)\).
Thus \(\delta/2\le1-\sigma\le\delta\). Let \(H\) be holomorphic with
\(\Rea H=\mathcal P_s\log\|u\|\) and \(\Ima H(0)=0\).
For \(v_i^s(x)=v_i(sx)\) set
\begin{equation}\label{eq:normalized}
 U(x)=e^{-H(sx)}u(sx),\qquad
 h_i(x)=\log\frac{M}{|v_i^s(x)U(x)|}.
\end{equation}
The boundary data for \(\Rea H\) are real analytic, so \(H(sx)\)
and \(U(x)\) extend holomorphically past \(\T\). We have \(\|U\|=1\) on
\(\T\) and \(\|U\|\le1\) on \(\E\). Each \(h_i\) is positive
harmonic and
\begin{equation}\label{eq:positive}
       h_i(x)=(\mathcal P_s L_i)(sx)
                \le C\big((1-|x|)^{-1}+L\big).
\end{equation}

\subsection{Interpolation with a common denominator}\label{sec:interp}
We distribute interpolation nodes by a measure whose total mass
controls the degree. The local mass bound \eqref{eq:arc} will control
the multiplicities near each point and hence the bit length after
clearing denominators. Write \(P_x(\zeta)=(1-|x|^2)/|\zeta-x|^2\)
for the Poisson kernel.
Take \(A=2\) and define
\[
                 d\mu=\Big(A L+\sum_i h_i\Big)\,dm
\]
on \(\T\). Equation~\eqref{eq:positive} at zero gives
\(\mu(\T)\lesssim L\). On any arc \(I\) of angular length \(t\le1\),
centered at \(\xi\), we have \(P_{(1-t)\xi}\ge 4/(9t)\) on \(I\).
Therefore
\begin{equation}\label{eq:arc}
                         \mu(I)\lesssim 1+tL .
\end{equation}

Divide the upper semicircle into \(\lceil\pi/\delta\rceil\) equal arcs
and reflect them onto the lower semicircle. The lengths lie between
\(\delta/2\) and \(\delta\). Since \(\mu\) is conjugation invariant,
paired arcs have equal mass. For an arc \(I\) with center \(\xi_I\),
set \(a_I=(1-\delta/8)\xi_I\).
Use a finite Blaschke product \(B=P/Q\) given by
\[
 B(x)=\prod_I\left(\frac{x-a_I}{1-\bar a_I x}\right)^{m_I},
 \quad m_I=\left\lceil C_2\mu(I)/\delta\right\rceil,\qquad
 Q(x)=\prod_I(1-\bar a_I x)^{m_I}.
\]
Conjugate nodes have the same multiplicity, so \(P,Q\) are real.
Summing the multiplicities adds at most one rounding unit per arc,
so the degree \(N\) of \(B\) satisfies \(N\lesssim L/\delta\).
For \(|x|\le\sigma\) and \(\zeta\in I\),
\(|1-\bar a_I x|\le|\zeta-x|+5\delta/8\le3|\zeta-x|\). Hence
\[
 -\log\left|\frac{x-a_I}{1-\bar a_I x}\right|
 \ge \frac{(1-|a_I|^2)(1-|x|^2)}{2|1-\bar a_I x|^2}
 \ge\frac{\delta}{144}P_x(\zeta).
\]
Taking \(C_2=144\) and integrating over the arcs gives
\begin{equation}\label{eq:blaschke}
             -\log |B(x)|\ge A L+\sum_i h_i(x)
                                  \qquad(|x|\le\sigma).
\end{equation}

For the normalized column \(U\) in \eqref{eq:normalized}, we
interpolate both components at the same nodes by setting
\begin{equation}\label{eq:integralB}
 U_N(x)=\frac{1}{2\pi\ii}\int_{\T}
      \frac{U(\xi)}{\xi-x}\left(1-\frac{B(x)}{B(\xi)}\right)\dd\xi .
\end{equation}
After multiplication by \(Q(x)\), the numerator
\(Q(x)-P(x)/B(\xi)\) vanishes at \(x=\xi\). Dividing out \(\xi-x\)
leaves a polynomial in \(x\) of degree at most \(N-1\). Thus \(Q U_N\)
is a polynomial column of that degree or less, real by symmetry.
By Cauchy's formula the error in \eqref{eq:integralB} has a factor
\(B(x)\), so both components interpolate to multiplicity \(m_I\) at
each \(a_I\). Since \(|B|=1\) on \(\T\), \eqref{eq:blaschke} gives
\begin{equation*}\tag{\theequation a}\label{eq:relative}
 \|U_N(x)-U(x)\|\le\frac{|B(x)|}{1-\sigma}
      \le \frac{1}{2M}\min_i |v_i^s(x)U(x)|\qquad (|x|\le\sigma)
\end{equation*}
since \(e^{-2L}/(1-\sigma)\le\delta/2\).
In particular every row product of \(U_N\) is zero-free there.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:effective}]
\textbf{Step 1. The size of the common denominator.}
On \(\E\) we have \(|Q|\le2^N\). We also need the lower bound
\begin{equation}\label{eq:Qbound}
                         \log |Q(x)|\ge -C L/\delta .
\end{equation}
Indeed for \(x\ne0\) put \(\xi=x/|x|\). Then
\(\delta\le8|1-\bar a_I x|\) and
\(|\xi_I-\xi|\le2|1-\bar a_I x|\).
For \(\delta\le t\le1\), the total multiplicity of centers in
\(|\xi_I-\xi|\le t\) is at most \(C\delta^{-1}(1+tL)\).
The corresponding arcs lie in an interval of length at most \(5t\).
For \(t\le1/8\), \eqref{eq:arc} applies on that interval and rounding
adds at most \(10t/\delta\). For \(t>1/8\) the bound on \(N\)
suffices. To estimate the logarithmic loss, we count a center at
each dyadic scale \(t\ge\delta\) for which \(|\xi_I-\xi|\le t\).
Summing from \(t=1\) down to \(\delta\) and adding \(N\log 10\) bounds
\(\sum_I m_I\max(0,-\log|1-\bar a_I x|)\) by \(C L/\delta\).
At zero \(Q(0)=1\).

\noindent\textbf{Step 2. Rounding the column.}
Set \(B_0=L/\delta\). The polynomial column
\(P_0(z)=(Q U_N)(\sigma z)\) is bounded on \(\E\) by
\(\exp(C B_0)\). Its products with the rows \(v_i((1-\delta)z)\)
have modulus at least \(\exp(-C B_0)\) there, by
\eqref{eq:positive}, \eqref{eq:relative} and \eqref{eq:Qbound}.
Since \(s\sigma=1-\delta\), these rows are exactly those of
\(V_{R(1-\delta)}\) in the original notation. Cauchy's estimate
bounds each coefficient of \(P_0\) by \(\exp(C B_0)\) in modulus.
We round to the nearest multiples of \(h=2^{-\lceil C_3 B_0\rceil}\).
If the resulting \(Y\) vanishes at \(e\), we adjust its constant
term by one mesh unit. The rounded column \(\widehat P_0\) satisfies
\begin{equation*}\tag{\theequation a}\label{eq:round}
       \|\widehat P_0-P_0\|_{\E}\le 2(N+1)h .
\end{equation*}
For sufficiently large fixed \(C_3\) every product stays nonzero.
Division by \(h\) gives integer coefficients of bit length \(O(B_0)\)
without increasing the degree. This proves \eqref{eq:bound}.

\noindent\textbf{Step 3. Computing the constant.}
For each nonzero polynomial we bound its modulus from below on the
selected circles using its leading coefficient and the distances
to its roots. Geometric series and their first derivatives bound the
dyadic sums. Given \(N\le C_4 B_0\), it suffices to choose \(C_3\)
so that
\[
 8M(C_4 B_0+1)\exp(C B_0)2^{-C_3 B_0}<1
                              \qquad(B_0\ge1).
\]
For example one may use \(C_4 B_0+1\le(C_4+1)\exp(B_0)\).
Thus only strict upper bounds on finitely many constants are needed.
They can be taken by outward rational approximation, starting with
Proposition~\ref{prop:reduction}. This requires no access to the
open-disk solution.
\end{proof}

Return to the original rows and suppose that they and the radii
\(0<r<R\) are algebraic. We first search at \(s=\max(r,R/2)\),
so that \(0<\delta=1-s/R\le1/2\). We take an integer strictly above
\eqref{eq:bound} as a limit on degree and coefficient bit length.
For each integer column within these limits, we test \(Y(e)\ne0\)
and check that each \(v_i(sz)u(z)\) is nonzero on \(\E\) by root
isolation, rejecting identically zero products.
Failure excludes \(W_V(R)\), giving \(R_*\le R\).
On success a column \(u\) for \(V_s\) gives \(R_*\ge r\).
If \(r<s\), put \(u_r(z)=(Y_r(z),X_r(z))^t=u(rz/s)\). Then
\[
       m_r=\min_{i,\,|z|\le1}|v_i(rz)u_r(z)|>0.
\]
A change of the constant coefficient of \(Y_r\) by \(t\) with
\(|t|\max_{i,\,|z|\le1}|d_i(rz)|<m_r\) preserves nonvanishing
and can ensure \(Y_r(e)+t\ne0\). A rational approximation and
clearing denominators as in Section~\ref{sec:strict} give an integer
column for \(V_r\).
Now let \(r,R\) be the trisection points of an interval with positive
left endpoint. On success we retain the portion from \(r\) to the
right endpoint, and on failure the portion from the left endpoint
to \(R\). Either interval contains the radius clipped to the original
window and has two thirds of the previous length. The argument
includes equality at either trial point.

\section{A family of covers near the circle}\label{sec:covers}
From now on we assume \eqref{eq:separation}. For the sharp estimate
we need to locate the small row products. We study the punctured
spheres in \eqref{eq:targets}, treating the perturbations of all row
entries as independent complex parameters. This will let us estimate
their effect using only the uniform norm.

Fix a real solution on \(\D\) and denote its normalized coordinate
in \eqref{eq:coordinate} by \(f\).
For \(\lambda=(z,E)\) near \(\T\times\{0\}\), let
\[
 v_{i,\lambda}=v_i(z)+E_i,\qquad E\in\C^{p\times2},\qquad
 c_\lambda=\frac{c_1(z)}{v_{1,\lambda}c_1(z)},\qquad
 b_\lambda=(-n_{1,\lambda},d_{1,\lambda})^t .
\]
In the coordinate \(y\) of \(c_\lambda+b_\lambda y\) the admissible
set \(X_\lambda\) is \(\C\) minus \(p-1\) distinct finite points,
depending holomorphically on \(\lambda\). As a subset of the sphere
it also omits \(\infty\). In subscripts \(z\)
stands for \((z,0)\), and a derivative with respect to a parameter
will always be indicated explicitly. Besides ordinary conjugation
\(\bar\lambda=(\bar z,\bar E)\), we use the antiholomorphic
involution \(\lambda^*=(1/\bar z,\bar E)\). Its fixed slice is
\(\{|z|=1,\ E=\bar E\}\).

\subsection{Normalization and holomorphic dependence}
We need a family of covers on which \(f\) has a single-valued lift.
We normalize the covering domain to be \(\D\) on the fixed slice
\(\lambda=\lambda^*\) and allow its boundary to move off that slice.

\begin{lemma}\label{lem:cover}
On a neighborhood of \(\T\times\{0\}\) there are bounded Jordan
domains \(G_\lambda\) containing 0 and universal covers
\(\pi_\lambda:G_\lambda\to X_\lambda\), jointly holomorphic in
parameter and covering variable. The projection
\((\lambda,w)\mapsto(\lambda,\pi_\lambda(w))\) is a covering map
of the total spaces. We have \(G_{\bar\lambda}=\{\bar w:w\in G_\lambda\}\)
and \(\pi_{\bar\lambda}(\bar w)=\overline{\pi_\lambda(w)}\).
For \(\lambda=\lambda^*\) one has \(G_\lambda=\D\).

Locally about \(\lambda_0=(\zeta,0)\), \(\zeta\in\T\), there are
sphere homeomorphisms \(F_\lambda,h_\lambda\), equal to the identity
at \(\lambda_0\), continuous jointly and holomorphic in \(\lambda\)
at each fixed finite point. We have the commutative diagram
\begin{equation}\label{eq:motion}
 F_\lambda(0)=0,\qquad G_\lambda=F_\lambda(\D),\qquad
 \begin{CD}
 \D @>{F_\lambda}>> G_\lambda\\
 @V{\pi_\zeta}VV @VV{\pi_\lambda}V\\
 X_\zeta @>{h_\lambda}>> X_\lambda
 \end{CD}
 \,.
\end{equation}
The maps \(h_\lambda\) fix \(\infty\), are uniformly bi-Lipschitz
on \(\C\), and equal the identity outside a fixed compact set.
The maps \(F_\lambda\) fix \(\infty\). Parameter neighborhoods and
bounds on \(F_\lambda(\E)\) can be taken uniform in \(\zeta\).

There is a single-valued real holomorphic function \(w\) on an annulus
\(r_0<|z|<1\) with \(w(z)\in G_z\) and \(\pi_z(w(z))=f(z)\).
\end{lemma}

\begin{proof}
We first fix a base section for the covers. We then apply the
holomorphic dependence theorem for the Beltrami equation and normalize
the resulting covers on the slice \(\lambda=\lambda^*\).

\noindent\textbf{Step 1. A reference section.}
In a thin closed annulus around \(\T\), the finite punctures are
uniformly separated. Along each radius we can identify the fibers
continuously by small translations near the punctures, multiplied by
smooth cutoffs with disjoint supports. These identifications can be
chosen conjugation symmetric. In these coordinates we deform the
section \(f\) on the inner part of the annulus by moving its argument
radially to a fixed inner circle. Transporting the restriction to that
circle out to \(\T\), we obtain a continuous finite section avoiding
all punctures.

We approximate this section uniformly on \(\T\) by a real Laurent
polynomial \(\psi(z)\). The section stays a positive distance from the
punctures. Hence for a sufficiently close approximation and a thinner
annulus, \(\psi(z)\in X_\lambda\) for all small \(E\). For \(E=0\)
we can join the transported section to \(\psi\) by straight segments
near \(\T\). Together the two deformations give a homotopy through
real continuous sections from \(f\) to \(\psi\) on the inner annulus.

\noindent\textbf{Step 2. Local extension of the covers.}
The uniformization theorem gives a disk cover of each \(X_\lambda\),
since \(p\ge3\). At \(\lambda_0\) take the unique one with
\(\pi_\zeta(0)=\psi(\zeta)\) and \(\pi_\zeta'(0)>0\).
On the target plane, \(h_\lambda\) moves the finite punctures to
their new positions and \(\psi(\zeta)\) to \(\psi(z)\). We multiply
each displacement by a fixed smooth cutoff equal to one near the
point, with disjoint compact supports. For small parameter changes,
\(h_\lambda\) is a diffeomorphism. Its Beltrami coefficient is uniformly
small and depends holomorphically on \(\lambda\) in \(L^\infty\).

Pulling this coefficient back by \(\pi_\zeta\) gives
\(\mu_\lambda\) in \(\D\). We extend it to \(|x|>1\) by
\[
 \overline{\mu_{\lambda^*}(1/\bar x)}\,x^2/\bar x^2 .
\]
The coefficient on the sphere is still holomorphic in the parameters.
By the measurable Riemann mapping theorem with parameters
\cite[Theorem~11]{AB}, the unique quasiconformal solution \(H_\lambda\)
fixing \(0,1,\infty\) is jointly continuous and holomorphic in
\(\lambda\) at every fixed finite point. Equivalently one may use
\cite[Theorem~A]{ES} with \(l=0\), exponent \(3\) and
\(\|\mu_\lambda\|_\infty<1/\|\mathcal B\|_{L^3\to L^3}\) on a
smaller parameter ball, where \(\mathcal B\) is the Beurling transform.
Point evaluation is continuous on \(W^{1,3}_{\rm loc}(\C)\).
On \(\lambda=\lambda^*\) uniqueness implies commutation with
\(x\mapsto1/\bar x\), so \(H_\lambda(\D)=\D\).
The map
\[
  \widetilde\pi_\lambda=h_\lambda\pi_\zeta H_\lambda^{-1}
           \quad\text{on } H_\lambda(\D)
\]
is a holomorphic cover for each \(\lambda\), since the Beltrami
coefficients of \(h_\lambda\pi_\zeta\) and \(H_\lambda\) agree on
\(\D\). To prove joint holomorphy, fix \(w=H_\lambda(x)\).
Along the holomorphic graph through this point the value of the cover
is \(h_\lambda(\pi_\zeta(x))\), holomorphic in the parameter.
The derivative in the covering variable is jointly continuous by
local Cauchy integrals. Expanding from the graph back to the fixed
point \(w\) after a parameter increment \(v\), we obtain
\[
 \widetilde\pi_{\lambda+v}(w)
 = h_{\lambda+v}(\pi_\zeta(x))
   -\widetilde\pi'_\lambda(w)\big(H_{\lambda+v}(x)-w\big)+o(\|v\|).
\]
This proves complex differentiability in the parameters at fixed
\(w\), hence joint holomorphy.

\noindent\textbf{Step 3. Normalization and lifting.}
For \(a(\lambda)=\widetilde\pi_\lambda'(0)\), put
\[
 \chi(\lambda)=
 \left(\frac{\overline{a(\lambda^*)}}{a(\lambda)}\right)^{1/2},
 \quad F_\lambda=H_\lambda/\chi(\lambda),\qquad
 \pi_\lambda(w)=\widetilde\pi_\lambda(\chi(\lambda)w),
\]
taking \(\chi(\lambda_0)=1\).
On \(\lambda=\lambda^*\), the normalized disk covers take zero to
\(\psi(z)\) with positive derivative, so they agree there.
In a local angle coordinate for \(z\), this slice is totally real of
maximal dimension. We take the base charts to be products of short
annular sectors around \(\T\) and balls about \(E=0\). Every component
of an overlap meets the slice in a relatively open set. Hence the
Taylor coefficients at \(w=0\) agree on the overlap by analytic
continuation. The biholomorphism between the two universal covers
fixing zero is then the identity near zero, and consequently on the
whole domain. Thus both the domains and the covers agree.
The same uniqueness proves conjugation symmetry. A finite cover of
\(\T\) suffices. Recentering a chart amounts to composing each of
\(F_\lambda,h_\lambda\) on the right with its inverse at the new base
parameter. This gives the uniform local assertions.

By the horizontal maps in \eqref{eq:motion} the projection of total
spaces is locally the product of the identity and \(\pi_\zeta\).
Lifting the homotopy from \(\psi\) to \(f\) from the zero section
gives \(w\), holomorphic by local inversion and real by uniqueness.
\end{proof}

\subsection{Control of chords and inward displacements}
Since \(G_z\) need not be convex, we will take convex combinations
in the reference disk and estimate how the motion changes a chord.
In a chart based at \(\zeta\), for distinct \(x,y\in\E\), set
\[
 A_\lambda(x,y)=\log\frac{F_\lambda(x)-F_\lambda(y)}{x-y},
                      \qquad A_{(\zeta,0)}=0 .
\]
The logarithm is taken in a small parameter ball. Its real part is
bounded above by \(\log(K/|x-y|)\) for a uniform \(K>2\).
Schwarz's lemma for a half-plane on each complex line through the
base parameter gives, on a smaller ball,
\begin{equation}\label{eq:chords}
 |A_\lambda(x,y)|
 \le C(|z-\zeta|+\|E\|)\log(K/|x-y|).
\end{equation}
The branches vary continuously with the two distinct points, by
continuation along parameter segments. On the smaller ball, Cauchy's
estimates also give
\begin{equation*}\tag{\theequation a}\label{eq:parameter}
              \sup_{x\in\E}\|\partial_\lambda F_\lambda(x)\|\le C .
\end{equation*}
In particular, for \(\zeta=z/|z|\), the boundary of \(G_\lambda\) is
within \(C(||z|-1|+\|E\|)\) of \(\T\) pointwise in this chart.
The corresponding smaller and larger concentric disks bound
\(G_\lambda\) from inside and outside.

\begin{lemma}\label{lem:inward}
For the lift in Lemma~\ref{lem:cover} there are constants \(c,L>0\)
with
\begin{equation}\label{eq:depthweak}
       \dist(w(z),\partial G_z)\ge c(1-|z|)^L
\end{equation}
near \(\T\) on the inside. Let \(v\) be a bounded holomorphic
function on an inner annulus satisfying \(|v|\le1-\kappa\) near
\(\T\), for some \(\kappa>0\). For any fixed \(r<1\) sufficiently
close to one, put \(\rho=1-t^2\). As \(t\downarrow0\),
\begin{equation}\label{eq:inward}
  (1-t)w(\rho z)+t v(\rho z)+O(t^2)\ \in G_z
                            \qquad(r\le |z|\le1)
\end{equation}
for every error term bounded in modulus by a fixed multiple of \(t^2\).
\end{lemma}

\begin{proof}
\textbf{Step 1. Distance to the boundary.}
In the chart at \(\zeta\in\T\) write \(w(z)=F_z(x(z))\).
For \(\xi\in\T\), the expression
\[
 B(z)=\log(x(z)-\xi)+A_z(x(z),\xi)
\]
is a continuous logarithm of the nonvanishing holomorphic function
\(w(z)-F_z(\xi)\), so \(B\) is holomorphic. We can take the imaginary
part of the first logarithm uniformly bounded because \(x(z)-\xi\)
lies in a half-plane.
With \(K_1\) sufficiently large, \(H=\log K_1-\Rea B\ge1\).
By \eqref{eq:chords}, on a smaller chart,
\[
  \log(K/|x(z)-\xi|)\le C H(z),\qquad
  |\Ima B(z)|\le C(1+|z-\zeta|H(z)).
\]
At \(z=s\zeta\), the positive harmonic function \(H\) is bounded by
\(3H(s\zeta)\) in the disk of radius \((1-s)/2\) about \(z\).
The gradient estimate for \(\Ima B\) on this disk and the
Cauchy--Riemann equations give
\[
 \left|\frac{d}{ds}H(s\zeta)\right|\le C((1-s)^{-1}+H(s\zeta)).
\]
Starting on a fixed inner circle, where compactness gives a uniform
bound, integration yields \(H(s\zeta)\le C\log(2/(1-s))\).
Taking the infimum of \(|w(s\zeta)-F_{s\zeta}(\xi)|\) over \(\xi\)
proves \eqref{eq:depthweak}.

\noindent\textbf{Step 2. The inward displacement.}
For \eqref{eq:inward} put \(d=1-|z|\) and choose
\(0<\beta<1/(L+1)\). When \(d\ge t^\beta\), the distance of
\(w(\rho z)\) to the boundary of \(G_{\rho z}\) is at least
\(c t^{\beta L}\) by \eqref{eq:depthweak} near \(\T\) and compactness
farther inside. Since \(\beta L<1\), this dominates both the \(O(t)\)
displacement of the point and the \(O(t^2)\) motion of the boundary.

When \(d<t^\beta\), we work in the chart at \(z/|z|\).
Write \(w(\rho z)=F_{\rho z}(x)\) and set \(y=v(\rho z)\),
\(x'=(1-t)x+ty\). Then \(|x'|\le1-\kappa t\). We claim that
\[
                  F_z(x')-F_z(x)=x'-x+o(t)
\]
uniformly. Indeed for \(|x'-x|\ge t^2\), the log ratio in
\eqref{eq:chords} is \(O(t^\beta|\log t|)\) and \(|x'-x|\le2t\).
For shorter chords both differences are \(o(t)\), using the upper
bound \(C|x'-x|^{1-Ct^\beta}\) for the image chord.
Since \(F_z(x)-x=O(d)\) and
\(F_{\rho z}(x)-F_z(x)=O(t^2)\), the point in \eqref{eq:inward}
is within \(o(t)\) of \(F_z(x')\).
For every \(\xi\in\T\), \(|x'-\xi|\ge\kappa t\), and
\eqref{eq:chords} gives \(|F_z(x')-F_z(\xi)|\ge\kappa t/2\)
for small \(t\). This proves the inclusion.
\end{proof}

\section{Critical lifts and their perturbations}\label{sec:rigidity}
We now assume that \(V\) is critical. We first prove that every lift
from Lemma~\ref{lem:cover} extends across \(\T\) with unimodular values.
The same argument gives a strict inequality between two winding
numbers. We use their difference to estimate perturbations on a
fixed annulus \(r_1<|z|<1\) inside the unit circle.

\subsection{Matching at an inner circle}\label{sec:matching}
After changing the lift outside an inner circle, we must match its
projection there to a solution in the disk. We allow a correction to
the lift that extends outwards from the circle.
Fix \(r_0<r<1\) in the annulus of Lemma~\ref{lem:cover}.
For \(g(z)=\sum_{\ell\in\Z}g_\ell z^\ell\) write
\[
 \|g\|_r=\sum_{\ell\in\Z}|g_\ell|r^\ell .
\]
Let \(\mathcal A_r\) be the Banach algebra on the circle of radius
\(r\) with this norm, and let \(P_+\), \(P_-\) retain respectively
the nonnegative and strictly negative powers. We use the real
subspaces of functions with real Laurent coefficients when applying
the implicit function theorem.

Along the solution \(f\) use the branch \(W(z,y)\) of the inverse
of \(\pi_z\) with \(W(z,f(z))=w(z)\).
The branch exists in a neighborhood of the graph over each compact
subannulus. Write
\[
 M(z)=\partial_y W(z,f(z)),\qquad k=\wind_{|z|=r} M .
\]
Here \(M\) is holomorphic, single-valued and nonvanishing on
\(r_0<|z|<1\).
There is a factorization
\begin{equation}\label{eq:factor}
      M=z^k M_-M_+,\qquad a=z^kM_-,\qquad a^+(z)=M_-(1/z),
\end{equation}
where \(M_+\) is holomorphic and invertible in \(\D\) and \(M_-\)
is holomorphic and invertible on \(|z|>r_0\) including infinity,
with \(M_-(\infty)=1\). Indeed, \(z^{-k}M\) has winding number zero.
We choose the sign of \(\pm z^{-k}M\) so that its logarithm is real
on the positive radius. Exponentiating the strictly negative and
nonnegative parts of the Laurent series of this logarithm gives the
two factors, with the sign restored in \(M_+\).
In particular \(|a|=|a^+|\) on \(\T\).

After division by \(a\), the correction to the lift will have only
negative powers.

\begin{lemma}\label{lem:match}
For \(w_0\in\mathcal A_r\) close to \(w\) in \(\|\cdot\|_r\), there
exist \(f_0\in P_+\mathcal A_r\) close to \(f\) and
\(q_-\in P_-\mathcal A_r\) such that
\begin{align*}
 W(z,f_0(z))&=w_0(z)+a(z)q_-(z)\qquad (|z|=r),\\
 \|f_0-f\|_r+\|q_-\|_r&\lesssim\|w_0-w\|_r .
\end{align*}
If \(w_0=w+t a h+O(t^2)\) in this norm, with
\(h\in P_+\mathcal A_r\) fixed, then \(\|q_-\|_r=O(t^2)\).
The choices preserve reality.
\end{lemma}

\begin{proof}
The substitution \(f_0\mapsto W(\cdot,f_0)\) is analytic near \(f\)
in these algebras. Indeed the Taylor coefficients in \(y-f(z)\)
are holomorphic on a fixed thin annulus about \(|z|=r\), with
geometric bounds on its two boundary circles. Cauchy's formula gives
the same type of bounds in \(\mathcal A_r\).
In the equation
\[
             P_+\big((W(\cdot,f_0)-w_0)/a\big)=0
\]
the derivative in \(f_0\) at \((f,w)\) is multiplication by
\(M/a=M_+\), an isomorphism of \(P_+\mathcal A_r\).
The implicit function theorem gives \(f_0\). The quotient in
parentheses then has only negative powers and is the required
\(q_-\). Both depend analytically on \(w_0\), giving the norm bound.
For the stated variation we have \(f_0=f+t h/M_++O(t^2)\).
Thus the linear term \(t a h\) in \(W(\cdot,f_0)\) cancels the
one in \(w_0\), leaving \(q_-=O(t^2)\).
\end{proof}

The inner solution \(f_0\) preserves avoidance on \(|z|\le r\) by
compactness. Whenever \(w_0+a q_-\) extends holomorphically outwards
with values in \(G_z\), its projection agrees with \(f_0\) on the
circle. Continuity across the circle and Morera's theorem give one
holomorphic function on the union. The negative series \(q_-\)
is bounded on \(|z|\ge r\) by \(\|q_-\|_r\).

\subsection{The boundary value and the index}
By Lemma~\ref{lem:match}, a variation \(a h\) with \(h\in H^\infty\)
requires only a second-order correction. We use criticality to
exclude \(\|w+a h\|_{L^\infty(\T)}<1\).

\begin{proposition}\label{prop:reflection}
For a critical family satisfying \eqref{eq:separation}, the lift \(w\)
extends holomorphically through \(\T\) and satisfies
\begin{equation}\label{eq:reflection}
             |w|=1\ \text{ on }\T,\qquad
             n_w:=\wind_{\T}w< k .
\end{equation}
\end{proposition}

\begin{proof}
We first use criticality to compute a distance in \(L^\infty\).
A maximizing vector for the associated Hankel operator will then
give both assertions in \eqref{eq:reflection}.

\noindent\textbf{Step 1. Distance to bounded analytic functions.}
We use the usual Hardy spaces on \(\T\). A bounded holomorphic
function on an inner annulus is the sum of a bounded holomorphic
function on the disk and a negative Laurent series analytic through
\(\T\). In particular \(g=w a^+/a\) has boundary values. Since
\(|w(z)|\le1+O(1-|z|)\) and \(|a|=|a^+|\) on \(\T\), we have
\(\|g\|_\infty\le1\).

If \(\dist_{L^\infty}(g,H^\infty)<1\), choose
\(h_1\in H^\infty\) with \(\|g-h_1\|_\infty<1\).
Then \(h=-h_1/a^+\in H^\infty\) and \(v=w+a h\) has boundary norm
strictly below one since \(|a/a^+|=1\) on \(\T\). Averaging \(h\)
with its conjugate reflection preserves this bound, so we may take
\(h\) real. Poisson extension from \(\T\) recovers the disk part
of \(v\) exactly and the negative Laurent part up to an error
tending uniformly to zero at \(\T\). Consequently
\(|v|\le1-\kappa\) near \(\T\) for some \(\kappa>0\).
Set \(\rho=1-t^2\) and take
\[
 w_0(z)=(1-t)w(\rho z)+t v(\rho z)
        =w(z)+t a(z)h(z)+O(t^2)
\]
in \(\mathcal A_r\), using Cauchy estimates on neighboring circles.
By Lemma~\ref{lem:match}, \(\|q_-\|_r=O(t^2)\).
Lemma~\ref{lem:inward} therefore gives \(w_0+a q_-\in G_z\) on
\(r\le|z|\le1\) for \(r\) fixed sufficiently close to one.
Since \(\rho<1\), the corrected lift continues across \(\T\) and
stays in the open domains there. We project and glue to \(f_0\)
by Morera's theorem as after Lemma~\ref{lem:match}.
By \eqref{eq:coordinate} the result is a strict column,
contradicting criticality. Thus \(\dist_{L^\infty}(g,H^\infty)=1\).

\noindent\textbf{Step 2. A maximizing vector.}
Let \(H_g h=P_-(g h)\) for \(h\in H^2\), with \(P_-\) now the
orthogonal projection onto the strictly negative frequencies.
By Nehari's theorem \cite{Nehari} and Step 1,
\[
 \|H_g\|_{\rm op}=\dist_{L^\infty}(w a^+/a,H^\infty)=1.
\]
To check the first equality with our frequency convention, consider
\(q\mapsto\int_{\T}g q\dd m\) on analytic polynomials with \(q(0)=0\).
For nonzero \(q\) we can write \(q=z h_1h_2\) with
\(\|h_1\|_2\|h_2\|_2=\|q\|_1\) by removing the finite Blaschke
factor of \(q/z\) and taking a square root of the remaining factor.
Only the strictly negative frequencies of \(g h_1\) contribute to
the integral against \(z h_2\). Thus the functional has norm at most
\(\|H_g\|_{\rm op}\). By Hahn--Banach it extends to \(L^1\) with
the same norm. Its representing function in \(L^\infty\) has the
same strictly negative coefficients as \(g\), so their difference
belongs to \(H^\infty\). This bounds the distance by \(\|H_g\|_{\rm op}\).
The reverse inequality follows since analytic symbols have zero
Hankel operator.

For some \(0<q<1\), the matrix entries satisfy
\(|g_{-1-j-\ell}|\le Cq^{j+\ell}\) by Laurent expansion on an
inner circle. Hence \(H_g\) is Hilbert--Schmidt and thus compact.
Its operator norm is attained at a unit vector \(h_0\). Equality in
\[
           1=\|H_g h_0\|_2\le\|g h_0\|_2\le1
\]
implies that \(g h_0=H_g h_0\), since the orthogonal projection
preserves the norm of \(g h_0\). Also \(H_g^*H_g h_0=h_0\).
Row \(j\) and column \(\ell\) of the matrix have \(\ell^2\) norms
\(O(q^j)\) and \(O(q^\ell)\), respectively. By Cauchy--Schwarz the
coefficients of \(H_g h_0\) and \(h_0=H_g^*(H_g h_0)\) therefore
decay geometrically. Both functions extend through \(\T\).
By uniqueness of Laurent coefficients their quotient
\((H_g h_0)/h_0\) continues \(g\) meromorphically across \(\T\).
Boundedness excludes poles there. Since \(\|g h_0\|_2=\|h_0\|_2\)
and \(|g|\le1\), we have \(|g|=1\) wherever \(h_0\ne0\) on
\(\T\), and hence everywhere by continuity. Multiplication by
\(a/a^+\) gives the same extension and modulus assertions for \(w\).

\noindent\textbf{Step 3. The sign of the index.}
If \(m=\wind_{\T} g=n_w-k\) were nonnegative, we could factor
\(g=g_- z^m g_+\) as in \eqref{eq:factor}, now across \(\T\).
Both \(g_-\) and \(1/g_-\) have only nonpositive frequencies.
Their multiplication operators preserve the negative-frequency
subspace, so their compressions to \(H^2\) are mutual inverses.
Thus \(h\mapsto P_+(g h)\), the composition of multiplication by
\(z^m g_+\) with the compression for \(g_-\), would be injective.
This contradicts \(P_+(g h_0)=0\).
\end{proof}

\subsection{Quantitative control under perturbation}
We compare two lifts in the same family of covers. The inequality
\(k-n_w>0\) in \eqref{eq:reflection} allows us to choose a positive
weight on \(\T\) so that the linear term of the weighted relative
change has only strictly positive Fourier modes on an inner circle.
The condition that the perturbed lift stays inside its domain then
bounds these modes by the size of the perturbation.

\begin{proposition}\label{prop:perturb}
Let \(V^{(j)}=V+E_j\) have strict columns, where \(E_j\) is real
and holomorphic near \(\E\) and \(0<\eps_j=\|E_j\|_{\E}\to0\).
Use \eqref{eq:coordinate} with \(c_\lambda,b_\lambda\) at
\(\lambda=(z,E_j(z))\), and suppose the resulting \(f_j\) converge
locally uniformly to \(f\) in \(\D\). On a fixed annulus
\(r_1<|z|\le1\) the lifts \(w_j\) obtained by
continuing the inverse branch near \(w\) from an inner circle exist
for all large \(j\).
There are holomorphic \(H_j\) in \(\D\) with
\(\Rea H_j>0,\ H_j(0)=1\), such that for \(r_1<|z|<1\),
\begin{equation}\label{eq:perturb}
 |w_j-w|+(1-|z|)|w_j'-w'|
                    \le C\eps_j(1+|H_j(z)|).
\end{equation}
\end{proposition}

\begin{proof}
We estimate the nonpositive coefficients on a fixed inner circle
and the positive coefficients by a one-sided boundary inequality.

\noindent\textbf{Step 1. The linearization on the inner circle.}
By \eqref{eq:reflection} we can increase \(r_0\) so \(w\) has no
zeros in the annulus. Fix \(r\in(r_0,1)\).
For large \(j\), \(v_{1,\lambda}c_1(z)\ne0\) on \(\E\), so \(f_j\)
is holomorphic there. Local uniform convergence gives an inverse
branch along \(f_j\) near \(|z|=r\). Since inclusion of this thin
annulus into the full annulus is a homotopy equivalence, the covering
property in Lemma~\ref{lem:cover} allows continuation of the lift
up to \(\T\) and, for each \(j\), holomorphically across it.

Write \(d=k-n_w\ge1\). Applying the Laurent factorization to \(M/w\)
on the inner annulus gives
\[
 M/w=z^d L_- L_+,\qquad
 J(z)=\frac{1}{L_-(z)L_-(1/z)} .
\]
The factors have the properties in \eqref{eq:factor}. In particular
\(J\) is positive on \(\T\) and holomorphic and invertible around it.
Let \(\alpha_j=\|f_j-f\|_r\to0\), using convergence on a larger
compact subdisk. In \(\mathcal A_r\) we have
\begin{equation}\label{eq:linearized}
 T_j:=J(1-w_j/w)
  =-z^d\,\frac{L_+}{L_-(1/z)}(f_j-f)
       + O(\eps_j+\alpha_j^2).
\end{equation}
This follows by analytic substitution as in Lemma~\ref{lem:match}.
The parameter functions \(E_j\) have \(\mathcal A_r\) norm
\(O(\eps_j)\) by Cauchy's estimate. No derivative bound at \(\T\)
is used.

Set \(\omega_j=\eps_j+\alpha_j^2\) and decompose
\(T_j=T_j^{\le0}+T_j^{>0}\) by Laurent powers.
In the leading term of \eqref{eq:linearized} the factor multiplying
\(z^d\) is holomorphic in the disk. Since \(d\ge1\), this term has
only strictly positive powers. Thus
\(\|T_j^{\le0}\|_r\lesssim \omega_j\).

\noindent\textbf{Step 2. The one-sided boundary inequality.}
On \(\T\) we have \(w_j(z)\in F_{(z,E_j(z))}(\D)\) by
\eqref{eq:motion}, so \(|w_j|\le1+C\eps_j\) by \eqref{eq:parameter}.
Since \(J>0\) and \(|w|=1\) on \(\T\),
\[
 \Rea T_j=J(1-\Rea(w_j/w))\ge -C\eps_j
                    \qquad\text{on }\T.
\]
By the bound on the nonpositive coefficients,
\(\Rea T_j^{>0}+C'\omega_j\) is nonnegative on \(\T\) and hence
on \(\E\). Its mean on \(\T\) is \(C'\omega_j\), since
\(T_j^{>0}(0)=0\). This mean bounds the modulus of every Fourier
coefficient. The positive coefficients of \(T_j^{>0}\) are twice
the corresponding coefficients of the real part, so each has modulus
at most \(2C'\omega_j\). Summing with weights \(r^\ell\) yields
\(\|T_j\|_r\lesssim \omega_j\).
The coefficient of \(f_j-f\) in \eqref{eq:linearized} is invertible
in \(\mathcal A_r\). Since \(\alpha_j\to0\), we can absorb the
quadratic term for large \(j\), obtaining
\[
                   \alpha_j\lesssim\eps_j+\alpha_j^2,
               \qquad\text{so}\qquad \alpha_j\lesssim\eps_j .
\]
It follows that \(\omega_j=O(\eps_j)\). For large fixed \(C''\),
\(H_j=1+T_j^{>0}/(C''\eps_j)\) has positive real part and \(H_j(0)=1\).
The nonpositive series and its derivative are \(O(\eps_j)\) on
\(|z|\ge r_1>r\). For the positive powers we use Schwarz--Pick in
the form \(|H_j'|\le2\Rea H_j/(1-|z|^2)\).
Differentiating \(w_j=w(1-T_j/J)\) now proves \eqref{eq:perturb}.
\end{proof}

The following estimate is uniform in the radius \(0<s<1\).
For the principal square root we have
\(\Rea\sqrt{H_j}\ge |H_j|^{1/2}/\sqrt2\). Since the left side
has mean one on \(|z|=s\),
\begin{equation}\label{eq:weakL}
     m\{t:|H_j(se^{it})|>B\}\le \sqrt{2/B}
                                   \qquad(B>0).
\end{equation}

\section{The distribution of cusp excursions}\label{sec:cusps}
In the normalization \(u=c_1+b_1 y\) of \eqref{eq:coordinate},
the finite punctures give \(v_i u=D_{1i}(y-s_i)\) for \(i\ge2\).
Thus we need to control both growth at infinity and approach to
the finite punctures. In a single fiber, \eqref{eq:heightlog}
bounds the logarithm of \(2+|y|+\sum_{i=2}^p|y-s_i|^{-1}\)
in terms of cusp heights. To locate the excursions along \(\T\),
we must also track the motion of the cusps relative to the lift.

\subsection{Heights in a single fiber}
Fix \(\zeta=e^{it}\) and the disk cover \(\pi_\zeta\).
In this section \(s_i(\zeta)\) denotes the finite puncture
in \eqref{eq:targets}, and \(\HH=\{v:\Ima v>0\}\).
Around the omitted points choose disjoint punctured neighborhoods
of the form \(0<|q|<1\), with \(q=(y-s_i)/c\) at a finite puncture
and \(q=c'/y\) at infinity. We can choose the positive constants
\(c,c'\) uniformly. The inclusion of each punctured neighborhood
induces an injection on fundamental groups, so each component of its
inverse image covers it universally. Index these components by
\(\alpha\). For each one there is a conformal map \(A:\HH\to\D\)
onto that component with
\[
        q(\pi_\zeta(A(v)))=\exp(2\pi\ii v),\qquad
        A(v+1)=\gamma_\alpha A(v).
\]
The deck transformation \(\gamma_\alpha\) has no interior fixed point.
Its hyperbolic translation length
\(\inf_{x\in\D}d_{\rm hyp}(x,\gamma_\alpha x)\) is zero by
Schwarz--Pick applied to \(A\) at \(\ii y,\ii y+1\) as \(y\to\infty\).
Thus \(\gamma_\alpha\) is parabolic.

Write \(\xi_\alpha\in\T\) for its fixed point. In the coordinate
\(v=\ii(1+\bar\xi_\alpha x)/(1-\bar\xi_\alpha x)\) the map is
\(v\mapsto v+b_\alpha\) with \(b_\alpha\in\R\setminus\{0\}\).
Set \(h_\alpha=1/|b_\alpha|\) and
\begin{equation}\label{eq:height}
             Y_\alpha(x)=h_\alpha
                        \frac{1-|x|^2}{|\xi_\alpha-x|^2}.
\end{equation}
Thus \(Y_\alpha\) is the imaginary part in a half-plane coordinate
\(C_\alpha\) with translation of magnitude one.

Distinct components have distinct fixed points. Indeed, a discrete
group containing a translation has only translations in the stabilizer
of infinity. A nontrivial dilation factor there would yield arbitrarily
small translations by conjugation. The translation subgroup is cyclic.
A simple positive peripheral loop is primitive, as one sees in the
abelianization of the fundamental group of the punctured sphere.
Thus its deck transformation generates the cyclic stabilizer of the
fixed point. Different punctures give distinct classes up to sign
since \(p\ge3\), so they cannot share a fixed point. Two components
over the same puncture differ by a deck transformation. If their
fixed points agree, that transformation belongs to the stabilizer
just described and preserves the component.

\begin{lemma}\label{lem:horoballs}
Uniformly for these fibers, \(0<h_\alpha\le C\), and
\begin{equation}\label{eq:horosep}
       |\xi_\alpha-\xi_\beta|\ge2\sqrt{h_\alpha h_\beta}
                                      \qquad(\alpha\ne\beta).
\end{equation}
For \(y=\pi_\zeta(x)\),
\begin{equation}\label{eq:heightlog}
 \log\left(2+|y|+\sum_{i=2}^p |y-s_i(\zeta)|^{-1}\right)
                  \le C\left(1+\sup_\alpha Y_\alpha(x)\right).
\end{equation}
\end{lemma}

\begin{proof}
\textbf{Step 1. Bounded weights and separation.}
By Lemma~\ref{lem:cover} and compactness the covers are injective on
a common disk about zero. Since \(\gamma_\alpha(0)\) projects to the
same point as zero, it lies outside that disk. The formula
\[
  |\gamma_\alpha(0)|=(1+4h_\alpha^2)^{-1/2}
\]
therefore bounds \(h_\alpha\).

For separation, use the coordinate \(C_\alpha\) and the translation
\(T(v)=v+1\) in the deck group. A determinant-one matrix
\(\mat{a&b\\c&d}\) in the group with \(c\ne0\) satisfies \(|c|\ge1\).
Indeed, if \(0<|c|<1\), iteration of \(G\mapsto GTG^{-1}\) gives
\[
       c_{\rm new}=-c^2,\quad a_{\rm new}=1-ac,\quad
       b_{\rm new}=a^2,\quad d_{\rm new}=1+ac .
\]
The lower left entries tend to zero without vanishing. The upper
left entries remain bounded and tend to one, so the matrices converge
to \(T\) without ever reaching it. This contradicts discreteness.
For the parabolic fixing another point \(u\in\R\), let \(c\)
denote its lower left entry. Its height in this coordinate is
\(\Ima v/(|c||v-u|^2)\). This follows by conjugating the translation
of magnitude one by a real fractional linear map sending \(u\) to
infinity. The region where this height exceeds one has top at
\(1/|c|\le1\), so it misses \(\{\Ima v>1\}\). Hence the open disks
\(\{Y_\alpha>1\}\) in \(\D\) are pairwise disjoint.
Each is tangent to \(\T\) at \(\xi_\alpha\) and has radius
\(h_\alpha/(1+h_\alpha)\). Comparing the distances between their
centers with the sums of their radii gives \eqref{eq:horosep}.

\noindent\textbf{Step 2. Height and distance to a puncture.}
In the component parametrized by \(A\), the expression
\(\exp(2\pi\ii C_\alpha A(v))\) defines a bounded nonvanishing
function of \(q=\exp(2\pi\ii v)\) on the punctured disk.
Its winding number is \(1\) or \(-1\). After removal of the singularity
at zero this number is the order of vanishing there, so it must be
\(1\). Schwarz's lemma now gives \(Y_\alpha(A(v))\ge\Ima v\).
Hence \(\log(1/|q|)\le 2\pi Y_\alpha(x)\) there. Outside the
chosen neighborhoods the left side of \eqref{eq:heightlog} is
uniformly bounded.
\end{proof}

\subsection{Passages through moving ideal points}
In a chart based at \(e^{it}\) we transport the deck transformations
along \(\T\) by conjugation with \(F_{e^{is}}\).
By \eqref{eq:motion} the conjugates are deck transformations of the
new cover corresponding to the same peripheral loops. To see why the
identifications agree on short arcs, observe that a deck map is
determined by its value at zero. This value continues uniquely by
path lifting in the cover of total spaces. For uniform estimates we
subdivide the circle into finitely many arcs, each lying with a fixed
margin in one chart, and recenter as in Lemma~\ref{lem:cover}.

Write \(\xi_\alpha(t),h_\alpha(t)\) for the resulting point and weight.
The boundary curves \(\xi_\alpha\) have holomorphic continuations in
the base variable and uniform derivative bounds in the local charts.
For nearby angles,
\begin{equation}\label{eq:weightchange}
 \left|\log\frac{h_\alpha(s)}{h_\alpha(t)}\right|
        \le C|s-t|\log\frac{K}{h_\alpha(t)}
\end{equation}
for a fixed large \(K\).
Indeed \(|\xi_\alpha-\gamma_\alpha(0)|
=2h_\alpha/\sqrt{1+4h_\alpha^2}\).
Both endpoints move by the same \(F\), since \(F(0)=0\).
Thus \eqref{eq:chords} controls the logarithmic change of this
length. The uniform upper bound on \(h_\alpha\) gives the stated
estimate for the weight.

The lift \(w\) of Proposition~\ref{prop:reflection} moves across
the boundary curves with a uniform orientation. In the chart based
at \(\zeta\) let \(l(z)=F_z(w(\zeta))\). Then
\begin{equation}\label{eq:slope}
        \frac{\zeta(w'(\zeta)-l'(\zeta))}{w(\zeta)}
                      \in[c,C]\quad\text{for some }c>0 .
\end{equation}
The difference \(w-l\) vanishes at \(\zeta\) but is nonzero on the
inner side, so its zero has some finite order \(m\).
With \(x=F_z^{-1}(w(z))\) and \(\xi=w(\zeta)\), we first obtain
\(\log(K/|x-\xi|)=O(\log(1/|z-\zeta|))\) from \eqref{eq:chords}.
The logarithm of the chord ratio therefore tends to zero, giving
\[
           w(z)-l(z)=(x-\xi)(1+o(1)).
\]
Since \(\Rea((x-\xi)/\xi)<0\) on the inner side, the leading term
of \((w-l)/\xi\) maps the inward half-plane of tangent vectors to
the closed left half-plane. A monomial of order \(m\) sweeps out an
angle of \(m\pi\) on these vectors. Thus \(m=1\), and the inward
normal must map to a negative real number. This proves the sign
in \eqref{eq:slope}. The bounds are uniform by continuity
in each recentered chart and compactness. In particular, for
\(z=(1-d)\zeta\), \(d\downarrow0\),
\begin{equation}\label{eq:depth}
          1-|x|\asymp d,\qquad |x-w(\zeta)|\lesssim d .
\end{equation}

We allow a small change of phase in order to use the same estimates
after deforming the lift. For a real \(2\pi\)-periodic \(C^1\) function
\(\phi\) of sufficiently small \(C^1\) norm write
\[
                         W_\phi(t)=e^{-\ii\phi(t)}w(e^{it}).
\]
A center is an angle \(t_j\) at which \(W_\phi(t_j)=\xi_\alpha(t_j)\)
for some \(\alpha\). We count each such angle once modulo \(2\pi\),
including at shared endpoints of arcs. Attach to it the weight
\(a_j=h_\alpha(t_j)\) and write \(\zeta_j=e^{it_j}\).
We use \(d(t,s)=|e^{it}-e^{is}|\) and write \(Y_{\alpha,t}\)
for \eqref{eq:height} in the fiber at \(e^{it}\).

\begin{lemma}\label{lem:centers}
Distinct centers satisfy
\begin{equation}\label{eq:packing}
              d(t_j,t_k)\gtrsim\sqrt{a_j a_k}.
\end{equation}
In particular at most \(C/u\) centers have \(u\le a_j<2u\).
For fixed positive comparison constants suppose
\[
         1-|x|\asymp b,\qquad |x-W_\phi(t)|\lesssim b
\]
with \(b>0\) sufficiently small. For any \(\alpha\) with
\(Y_{\alpha,t}(x)>1\), there is a center \(t_j\) for which
\begin{equation}\label{eq:projheight}
   a_j\asymp h_\alpha(t),\qquad
   Y_{\alpha,t}(x)\lesssim
         \frac{a_j b}{(b+d(t,t_j))^2}.
\end{equation}
All constants are uniform for the allowed phases.
\end{lemma}

\begin{proof}
\textbf{Step 1. Locating a crossing.}
Choose a local argument \(\theta=\arg(W_\phi/\xi_\alpha)\) near zero.
For \(|\theta|\) small we have \(0<c\le\theta'\le C\).
Indeed, the parameter derivative of \(F\) is continuous in its
boundary argument by Cauchy's formula, so \eqref{eq:slope} persists
for nearby arguments and small \(\|\phi\|_{C^1}\).
Starting from a small angular gap, we can therefore reach a zero of
\(\theta\) on a fixed short arc at a distance comparable to the gap.
This zero is unique on a sufficiently short arc, since the angular
difference remains small throughout any such arc containing a zero.

\noindent\textbf{Step 2. Separation of centers.}
For two nearby centers put \(D=d(t_j,t_k)\). Continue the fixed
point at \(t_k\) to \(t_j\). By local uniqueness it differs from
the fixed point there, and by the derivative bounds the two points
are at most \(C D\) apart. By Lemma~\ref{lem:horoballs} and
\eqref{eq:weightchange},
\[
          D\gtrsim\sqrt{a_j a_k}\,(a_k/K)^{C D}.
\]
Writing \(u=\sqrt{a_j a_k}\), we have \(a_k\gtrsim u^2\) since
\(a_j\) is bounded. Hence
\(u^{1+C' D}\lesssim D\) and \(u\lesssim D\), since
\(D^{-C'D/(1+C'D)}\) stays bounded as \(D\to0\).
For distant centers boundedness of the weights suffices. Counting
separated points on the circle proves the stated bound.

\noindent\textbf{Step 3. Height near a center.}
Put \(d_0=|\xi_\alpha(t)-W_\phi(t)|\). The depth of \(x\) gives
\(|x-\xi_\alpha(t)|\gtrsim b\), so the triangle inequality yields
\(|x-\xi_\alpha(t)|\asymp b+d_0\).
Height greater than one implies \(h_\alpha(t)\gtrsim b\) and
\(d_0\lesssim\sqrt{b h_\alpha(t)}\).
The preceding angular estimate gives a center at distance
\(O(d_0)\), and \eqref{eq:weightchange} gives comparable weights
since \(\sqrt b\log(K'/b)\) is bounded. Substitution in
\eqref{eq:height} proves \eqref{eq:projheight}.
\end{proof}

For the original solution we can now discard the angles at which a
large height could interfere with a lower bound on spherical area.

\begin{corollary}\label{cor:good}
For each sufficiently small \(d>0\), outside a set of angles of
normalized length at most \(1/4\), the point
\(x=F_z^{-1}(w(z))\), \(z=(1-d)e^{it}\), satisfies
\[
 \sup_\alpha Y_{\alpha,t}(x)\le C .
\]
Here and below the motion at \(z\) is based at \(e^{it}\).
In particular \(\pi_{e^{it}}(x)\) remains in a bounded set at a
fixed positive distance from every finite puncture.
\end{corollary}
\begin{proof}
By \eqref{eq:depth} and Lemma~\ref{lem:centers} with \(\phi=0\),
a height above \(B>1\) requires both
\(a_j\gtrsim B d\) and \(d(t,t_j)\lesssim\sqrt{a_j d/B}\).
There are at most \(C/u\) centers with \(u\le a_j<2u\), so their
arcs have total length at most \(C\sqrt{d/(Bu)}\). Summing over
dyadic \(u\gtrsim B d\) gives \(C'/B\). We fix \(B\) large enough
that this is at most \(1/4\). The last assertion follows from
\eqref{eq:heightlog}.
\end{proof}

\section{Spherical area and the lower bound}\label{sec:lower}
To bound the controller degree from below, we will integrate the
square of the controller's spherical derivative over a thin annulus.
The estimates so far concern the lift. We use the parameter dependence
in Lemma~\ref{lem:cover} to pass from the lift back to the controller
without a degree bound on the perturbed plants.

\subsection{Inverse branches over a compact part of the fiber}
Let \(\zeta=e^{it}\), \(z=(1-d)\zeta\), and
\(x=F_z^{-1}(w(z))\). Take an angle satisfying
\(\sup_\alpha Y_{\alpha,t}(x)\le C\) as in Corollary~\ref{cor:good}.
Write \(l(z')=F_{z'}(w(\zeta))\) in the chart based at \(\zeta\).
For an inverse branch near \(x\), we will estimate the parameter
derivatives separately from the \(O(d)\) derivative along the fiber.

\begin{lemma}\label{lem:inverse}
There is \(\kappa>0\) such that for \(|x'-x|\le\kappa d\),
\(x'\in\D\), the point \(y_0=\pi_\zeta(x')\) stays bounded and
away from the punctures. Let \(L(\lambda,y)\) be the inverse of
\(\pi_\lambda\) continued from \(L((\zeta,0),y_0)=x'\).
It is defined on a fixed-size neighborhood of \(((\zeta,0),y_0)\).
For \(\lambda=(z,E)\) with \(\|E\|\le d\) and \(y\) in a smaller
fixed neighborhood of \(y_0\),
\begin{equation}\label{eq:inverse}
 \partial_z L=l'(\zeta)+o(1),\qquad
 \|\partial_E L\|\le C,\qquad |\partial_y L|\le C d
\end{equation}
uniformly. At \(y=h_\lambda(y_0)\), \(L(\lambda,y)=F_\lambda(x')\).
\end{lemma}

\begin{proof}
By \eqref{eq:depth}, \(1-|x|\asymp d\).
Choosing \(\kappa\) small keeps \(1-|x'|\asymp d\) and
\(|x'-\xi_\alpha(t)|\asymp|x-\xi_\alpha(t)|\) for every \(\alpha\).
Thus \eqref{eq:height} and \eqref{eq:heightlog} keep \(y_0\)
bounded and uniformly separated from the punctures. On a disk
of fixed radius about \(y_0\) avoiding the punctures, let \(k\)
be the branch of \(\pi_\zeta^{-1}\) taking \(y_0\) to \(x'\).
Schwarz--Pick gives \(|k(y)-x'|\le C d\) on a smaller concentric
disk. For parameters in a fixed small neighborhood and \(y\) near
\(y_0\), we can therefore write the continued branch as
\begin{equation*}\tag{\theequation a}\label{eq:branch}
                   L(\lambda,y)=F_\lambda(k(h_\lambda^{-1}(y))).
\end{equation*}
This formula gives a continuous local inverse, which is holomorphic
by the covering property. At \(y=h_\lambda(y_0)\) it gives
\(F_\lambda(x')\).

Since \(|x'-w(\zeta)|=O(d)\), the argument of \(F_\lambda\) differs
from \(w(\zeta)\) by \(O(d)\). On a sufficiently small fixed product
neighborhood, \eqref{eq:chords} bounds the image chord by \(O(d^{1/2})\).
Thus \(L(\lambda,y)-F_\lambda(w(\zeta))=o(1)\) there uniformly.
Cauchy's formula on smaller fixed neighborhoods gives the first two
estimates in \eqref{eq:inverse} when \(|z-\zeta|+\|E\|\le2d\).

For these parameters \eqref{eq:chords} improves the bound on the
image chord to \(O(d^{1-Cd})=O(d)\). The neighborhood in \(y\) still
has fixed size. Since \(F_\lambda(w(\zeta))\) is independent of \(y\),
Cauchy's formula in \(y\) gives the last estimate.
\end{proof}

\subsection{Perturbations of unrestricted degree}\label{sec:area}
We prove a local bound implying both lower estimates in
Theorem~\ref{thm:sharp}.
For a critical \(V\) satisfying \eqref{eq:separation}, there are
\(c,\eps_0>0\) such that every controller \(K\) stabilizing
\(\widetilde V\) satisfies
\begin{equation}\label{eq:degreearea}
            \deg K\ge c/\eps,\qquad
            0<\eps=\|\widetilde V-V\|_{\E}<\eps_0 .
\end{equation}
Here the norm is the row norm in \eqref{eq:distance}.

\begin{proof}
Suppose otherwise. Then there are families \(V^{(j)}=V+E_j\)
with \(\eps_j=\|E_j\|_{\E}\downarrow0\) and stabilizing controllers
\(K_j\) for \(V^{(j)}\) such that \(\eps_j\deg K_j\to0\).
By criticality and \eqref{eq:separation}, every row of \(V\) has
a partner in \(\D\), as observed before Corollary~\ref{cor:normal}.
After we divide each controller column by its first row product for
\(V^{(j)}\), that corollary gives a locally uniformly convergent
subsequence. In the coordinates of Proposition~\ref{prop:perturb}
we therefore have \(f_j\to f\) locally uniformly in \(\D\).

\noindent\textbf{Step 1. A set of angles on each circle.}
Fix \(B\) so that \(\sqrt{2/B}\le1/4\) in \eqref{eq:weakL}.
For a large constant \(A\) depending on \(B\), we compare the lifts
on each circle at depth \(A\eps_j\le d\le2A\eps_j\).
Write \(\zeta=e^{it}\), \(z=(1-d)\zeta\) and \(x=F_z^{-1}(w(z))\).
For all large \(j\) and every such \(d\), Corollary~\ref{cor:good}
and \eqref{eq:weakL} give
\[
 m\{t:\sup_\alpha Y_{\alpha,t}(x)\le C,\ |H_j(z)|\le B\}
                 \ge 1-\tfrac14-\tfrac14=\tfrac12 .
\]
The set of angles may depend on \(d\). At each of these points
\(\eps_j/d\le1/A\), so \eqref{eq:perturb} and Cauchy's estimate
for \(E_j\) in \(\D\) give
\begin{equation}\label{eq:dercontrol}
 |w_j-w|\le C_B\eps_j,\qquad
 |w_j'-w'|+\|E_j'\|\le C_B/A .
\end{equation}
Write \(\lambda=(z,E_j(z))\) and \(x'=F_\lambda^{-1}(w_j(z))\).
Then
\[
               |F_\lambda(x')-F_\lambda(x)|\le C_B\eps_j
\]
by \eqref{eq:dercontrol} and \eqref{eq:parameter}.
The lower bound for the chord
in \eqref{eq:chords} gives
\[
       |x'-x|\le C(C_B d/A)^{1/(1+C d)} .
\]
Since \(d^{-Cd/(1+Cd)}\) stays bounded as \(d\to0\), we can make
this at most \(\kappa d\) by choosing \(A\) sufficiently large and
then \(j\) sufficiently large, uniformly over the indicated radii.

\noindent\textbf{Step 2. Spherical derivative.}
Put \(y_0=\pi_\zeta(x')\). By \eqref{eq:motion},
\[
 f_j(z)=\pi_\lambda(w_j(z))=\pi_\lambda(F_\lambda(x'))
       =h_\lambda(y_0).
\]
The branch from Lemma~\ref{lem:inverse} thus takes
\((\lambda,f_j(z))\) to \(w_j(z)\). By local uniqueness the identity
\(w_j(z')=L((z',E_j(z')),f_j(z'))\) holds near \(z\).
Differentiating along this parameter curve at \(z\) gives
\[
      (\partial_y L) f_j'
             = w_j'-\partial_z L-(\partial_E L)E_j'.
\]
Since \(w\) extends across \(\T\), \(w'(z)=w'(\zeta)+O(d)\).
By \eqref{eq:inverse} and \eqref{eq:dercontrol} the right-hand side
is \(w'(\zeta)-l'(\zeta)+O_B(1/A)+o(1)\). The leading term has
modulus bounded away from zero by \eqref{eq:slope}. We first take
\(A\) large enough to control the \(O_B(1/A)\) term and then \(j\)
large enough to control the \(o(1)\) term. Since
\(|\partial_y L|\le C d\), we obtain \(|f_j'|\gtrsim1/d\).

At these points \(f_j(z)=h_\lambda(y_0)\) is bounded, and so is the
column \(u_j=c_\lambda+b_\lambda f_j\). The derivatives of the two
basis columns along the parameter curve are bounded by
\eqref{eq:dercontrol}. Thus in \(\det(u_j,u_j')\) the terms from
differentiating the basis are bounded, while the coefficient of
\(f_j'\) is \(\det(c_\lambda,b_\lambda)=1\). It follows that
\[
        K_j^\#=\frac{|\det(u_j,u_j')|}{\|u_j\|^2}
             =\frac{|f_j'+O(1)|}{\|u_j\|^2}\gtrsim 1/d .
\]
This identity also holds at poles by changing projective chart.

\noindent\textbf{Step 3. Spherical area.}
A nonconstant rational map of degree \(N\) covers the sphere \(N\)
times counting multiplicities. Thus \(\int_\C (K_j^\#)^2\,dA=\pi\deg K_j\)
for Euclidean area \(dA\), with both sides zero for a constant map.
On every circle of radius \(1-s\) in the annulus, the bound
\(K_j^\#\gtrsim1/s\) holds on at least half the angles. Since
\(1-s\) is bounded away from zero, integration in polar coordinates gives
\[
           \pi\deg K_j\gtrsim
                \int_{A\eps_j}^{2A\eps_j}\frac{\dd s}{s^2}
                     \gtrsim\eps_j^{-1}.
\]
This contradicts \(\eps_j\deg K_j\to0\).
\end{proof}

Only the controller enters the area integral. The Cauchy estimate
in \eqref{eq:dercontrol} uses only the uniform norm of the perturbation,
so its degree is unrestricted. For large \(n\), \eqref{eq:degreearea}
gives \(\Delta_n(V)\gtrsim1/n\). For the radial family,
\(\|V_r-V\|_{\E}\le C(1-r)\) gives the radial lower bound as
\(r\uparrow1\).

\subsection{Simultaneous stabilization of proper subfamilies}\label{sec:subfamilies}
We use \eqref{eq:slope} to study what happens when we add a row
to a critical family satisfying \eqref{eq:separation}.

\noindent\textbf{Step 1. Adding a row to a critical family.}
Let \(V\) be such a family and \(u\) any solution on \(\D\).
We claim that any additional rational row
with a direction distinct from all the others on a nonempty open arc
has product with \(u\) vanishing arbitrarily close to that arc.
We may shorten the arc to avoid poles and work in the normalization
\eqref{eq:coordinate}. The new forbidden value is then a holomorphic
section \(y(z)\in X_z\) near an ordinary point \(\zeta\) of the arc.

In the fiber over \(\zeta\), inverse images of \(y(\zeta)\) accumulate
at every \(\xi\in\T\). Indeed each cap \(\D\cap D(\xi,r)\) contains points outside
all the disks \(\{Y_\alpha>1\}\). Otherwise the connected cap would
lie in just one disk by Lemma~\ref{lem:horoballs}. The closure of
the cap contains an arc of \(\T\), whereas the closed disk meets
\(\T\) at only one point. Choose one point outside all the disks in
each shrinking cap. By \eqref{eq:heightlog} their projections stay in
a compact subset of \(X_\zeta\), on which the hyperbolic distance to
\(y(\zeta)\) is bounded. Join each projection to \(y(\zeta)\) by a
path of uniformly bounded hyperbolic length. Lifting from the chosen
points gives preimages of \(y(\zeta)\) at bounded hyperbolic distance
from them, so these preimages also tend to \(\xi\).

\noindent\textbf{Step 2. Zeros near the arc.}
Take \(x_j\to\xi=w(\zeta)\) with \(\pi_\zeta(x_j)=y(\zeta)\).
On a fixed disk about \(y(\zeta)\) avoiding the punctures, let
\(k_j\) be the inverse branch with \(k_j(y(\zeta))=x_j\).
As in \eqref{eq:branch}, the holomorphic lifts of \(y(z)\) through
these points are
\[
                     l_j(z)=F_z(k_j(h_z^{-1}(y(z)))) .
\]
For \(z\) in a sufficiently small closed disk about \(\zeta\),
the arguments of \(k_j\) lie in a compact subdisk. Schwarz--Pick
bounds the hyperbolic distance of the images from \(x_j\) uniformly,
so the images tend uniformly to \(\xi\). Joint continuity gives
\(l_j(z)\to l(z)=F_z(\xi)\) uniformly there.
By \eqref{eq:slope}, \(w-l\) has a simple zero at \(\zeta\).
Rouch\'e's theorem gives zeros of \(w-l_j\) tending to \(\zeta\).

These zeros lie inside \(\T\). Indeed on \(\T\) the lift \(w\) is
on the boundary, and immediately outside it is exterior to \(G_z\).
For the latter assertion, at \(z=(1+d)\zeta'\) the leading term
in \eqref{eq:slope} points strictly outward, uniformly for
\(\zeta'\) near \(\zeta\). If \(w(z)=F_z(x)\) with \(x\in\E\),
then \eqref{eq:chords} would give
\(x-w(\zeta')=w(z)-F_z(w(\zeta'))+o(d)\), which contradicts
\(|x|\le1\). At each of the resulting interior zeros the projection
of \(w\) equals \(y(z)\), so the product of the added row with \(u\)
vanishes, as claimed.

\noindent\textbf{Step 3. The proper subfamilies.}
Every proper subfamily inherits the open solution and the separation
condition. If it has at least three members and admits no strict
column, it is critical. Applying the claim to a deleted row contradicts
the original open solution.

For two rows we normalize by the first and, after a sign adjustment,
take a real holomorphic logarithm of the second product.
We interpolate this logarithm by a real polynomial to the orders of
all zeros of \(D_{12}\) in \(\D\). The signed exponential of that
polynomial agrees with the original product modulo \(D_{12}\) at
each such zero. Hence \eqref{eq:coordinate} gives a holomorphic
solution across \(\E\), as \(D_{12}\ne0\) on \(\T\).
A single row has a B\'ezout column. In both cases
Section~\ref{sec:strict} gives a proper rational stabilizer.

\section{A holomorphic displacement of the lift}\label{sec:deformation}
For the upper bound in Theorem~\ref{thm:sharp} we need extra room
for approximation near the centers of large weight. Fix an open
solution for the critical family and let \(\rho=1-\eta\), with
\(\eta>0\) small. We will move its lift to obtain a solution on a
domain extending beyond \(\overline{D_\rho}\), with a greater width
of continuation near those centers. Throughout, we keep the punctures
in the fiber over the original base point \(z\).

\subsection{Moving the centers with the phase}
Among the centers of Lemma~\ref{lem:centers} for phase zero we retain
those with initial weight \(a_j\ge\eta\). For each of them set
\begin{equation}\label{eq:scales}
        T_j=(a_j/\eta)^{1/2},\qquad
        \ell_j=\eta\sqrt{T_j}.
\end{equation}
These are finitely many indices, with \(1\le T_j\le C/\sqrt\eta\).
Fix \(\kappa_0>0\) small enough for Lemma~\ref{lem:centers} and
consider real \(2\pi\)-periodic \(C^1\) phases with
\(\|\phi\|_\infty\le\sqrt\eta\) and \(\|\phi'\|_\infty\le\kappa_0\).
To follow any initial center, vary the phase along \(s\phi\),
\(0\le s\le1\). The positive lower bound for the angular derivative
in the proof of Lemma~\ref{lem:centers} bounds the speed of the
crossing by \(C\|\phi\|_\infty\). Thus the center stays in its original
chart and continues uniquely to a center \(t_j(\phi)\) displaced by
\(O(\|\phi\|_\infty)\). Reversing the path shows that every center
for \(\phi\) arises in this way.

By \eqref{eq:weightchange}, the weights of retained centers remain
comparable to \(a_j\), since \(\sqrt\eta\log(K/\eta)\to0\).
For an omitted weight \(a<\eta\), the new weight is bounded by
\(K(a/K)^{1-C\sqrt\eta}=O(\eta)\).
We keep \(a_j,T_j,\ell_j\) at their initial values
in \eqref{eq:scales}, even as the angles move.
We abbreviate \(t_j=t_j(\phi)\), \(\zeta_j=e^{it_j}\) and
\(D_j(t)=\ell_j+d(t,t_j)\).
Define
\begin{equation}\label{eq:BM}
 B(t)=\eta+\sum_j\frac{\ell_j^3}{D_j(t)^2},\qquad
 M_0(t)=\frac1\eta+\sum_j\frac{a_j}{D_j(t)^2},\qquad
 H(t)=B(t)M_0(t).
\end{equation}
The width of continuation will be proportional to \(B\). In
Proposition~\ref{prop:deform} we bound the logarithmic growth on two
curves by a constant times \(H\). In Section~\ref{sec:approximation}
we use the integral of \(M_0=H/B\) over each short arc to choose
the number of rational factors on that arc.

\begin{lemma}
Uniformly in these phases,\label{lem:width} \(B\) has bounded Lipschitz constant,
\(\eta\le B\lesssim\eta^{3/4}\), \(B(t)\lesssim D_j(t)\) for
every \(j\), and
\begin{gather}
 \sum_j\ell_j^2 \lesssim\eta,\qquad
 \sup_t\sum_j\frac{\ell_j^2}{D_j(t)^2}\lesssim1,\qquad
 \sup_t\sum_j\frac{\ell_j^2}{D_j(t)}\lesssim\eta^{3/4},
                                                    \label{eq:widthsum}\\
 \sup_s\int_{\T} M_0(t)\log\frac{8}{\eta+d(t,s)}\dd m(t)
                          \lesssim\eta^{-1}.       \label{eq:logcost}
\end{gather}
\end{lemma}

\begin{proof}
\textbf{Step 1. Sums over the centers.}
The new weights are comparable to the initial ones, so
\eqref{eq:packing} gives \(d(t_j,t_k)\gtrsim\eta T_jT_k\).
Group the indices by \(T\le T_j<2T\) for powers of two between \(1\)
and \(C/\sqrt\eta\). Within a group the separation is at least a
constant times \(\eta T^2\). Thus there are \(O(1/(\eta T^2))\)
indices in the group and
\(\sum\ell_j^2\lesssim\sum_T\eta/T\lesssim\eta\).
For a fixed \(t\), at most one index in all the groups can satisfy
\(d(t,t_j)<c\eta T_j\) for a sufficiently small fixed \(c>0\),
since \(T_j+T_k\le2T_jT_k\).
The exceptional term, if present, contributes at most one to the
sum with denominator \(D_j^2\). In any group whose nearest center is
nonexceptional, this center contributes \(O(1/T)\). In every group,
after the nearest center the ordered distances are bounded below by
constant multiples of \(k\eta T^2\), \(k\ge1\). These remaining
centers together contribute \(O(T^{-3})\) per group.
For the sum with denominator \(D_j\) the nearest point in each group
contributes \(O(\eta\sqrt T)\) and the others at most
\(C\eta T^{-1}\log(2/\eta)\) together. Summing the dyadic bounds
gives \eqref{eq:widthsum}.

\noindent\textbf{Step 2. Bounds for the width.}
Since \(\ell_j\lesssim\eta^{3/4}\) and \(|D_j'|\le1\) almost
everywhere, \eqref{eq:widthsum} gives
\[
 |B'(t)|\le 2\sum_j\frac{\ell_j^3}{D_j(t)^3}\lesssim 1,\qquad
 B(t)\le\eta+C\eta^{3/4}\sum_j\frac{\ell_j^2}{D_j(t)^2}
                                      \lesssim\eta^{3/4}.
\]
The finite sum defining \(B\) is absolutely continuous, so the first
bound gives the uniform Lipschitz estimate. At \(t_k\) the \(k\)-th
summand equals \(\ell_k\) and no other index can be exceptional.
Multiplying the nonexceptional estimates \(O(T^{-1}+T^{-3})\)
by \(C\eta\sqrt T\) and summing gives \(O(\eta)\) for the other terms.
Thus \(B(t_k)\lesssim\ell_k\), and the Lipschitz estimate yields
\(B(t)\lesssim D_k(t)\).

\noindent\textbf{Step 3. The logarithmic integral.}
For \eqref{eq:logcost}, let \(L_s(t)=\log(8/(\eta+d(t,s)))\).
Its integral is bounded independently of \(s,\eta\).
We first estimate the contribution from a single center, using
\begin{equation}\label{eq:logaverage}
 \int_{\T}\frac{\ell_j L_s(t)}{D_j(t)^2}\dd m(t)
               \lesssim 1+L_s(t_j).
\end{equation}
Indeed, when \(d(t_j,s)\le2\ell_j\), the part within \(4\ell_j\)
of \(s\) is bounded by the average of the logarithm on that scale
times a constant, and elsewhere \(L_s\le L_s(t_j)\).
If \(d(t_j,s)=D>2\ell_j\), the region within \(D/2\) of \(s\)
contributes at most \(C(\ell_j/D)(1+L_s(t_j))\), and elsewhere
\(L_s\le L_s(t_j)+\log 2\). These estimates use
\(\int_0^a\log(8/(\eta+x))\dd x\le a(1+\log(8/(\eta+a)))\).
In a group of separation \(\gtrsim\eta T^2\), summing
\(1+L_s(t_j)\) gives \(O((\eta T^2)^{-1}+\log(2/\eta))\)
by ordering distances and integrating the decreasing logarithm.
Multiplying by \(a_j/\ell_j\asymp T^{3/2}\) in
\eqref{eq:logaverage} and summing gives
\[
    C\eta^{-1}\sum_T T^{-1/2}
            +C\eta^{-3/4}\log(2/\eta)\lesssim\eta^{-1}.
\]
The constant term of \(M_0\) also satisfies \eqref{eq:logcost}.
\end{proof}

We use the real part of a holomorphic function to move the lift
inwards. Its imaginary part shifts the centers, so choosing the phase
becomes a fixed point problem.

\begin{lemma}\label{lem:phase}
For every sufficiently small fixed \(\tau>0\) and all small \(\eta\),
there is an odd real \(2\pi\)-periodic \(C^1\) phase \(\phi\) with
\(\|\phi\|_\infty\le\sqrt\eta\) and
\(\|\phi'\|_\infty\le\kappa_0\) for which the real rational function
\begin{equation}\label{eq:P}
 P(z)=\tau\left(\eta+\sum_j\ell_j^2
        \frac{1+(1-\ell_j)\bar\zeta_j z}{1-(1-\ell_j)\bar\zeta_j z}
                                                   \right)
\end{equation}
with centers \(t_j(\phi)\) satisfies
\(\Ima P(e^{it})=\phi(t)\). It has
\begin{equation}\label{eq:Pbound}
 \Rea P(e^{it})\asymp \tau B(t),\qquad
 \|P\|_{\E}\lesssim\tau\eta^{3/4},\qquad
 \|P'\|_{\E}\lesssim\tau .
\end{equation}
For some fixed \(c>0\), \(P\) is holomorphic with the same derivative
bound on a neighborhood of
\(\{s e^{it}:0\le s\le1+c B(t),\,t\in\R\}\).
\end{lemma}

\begin{proof}
For each odd phase in the stated class, form \(P\) using its
continued centers. Since
\(|1-(1-\ell_j)\bar\zeta_j e^{it}|\asymp D_j(t)\),
Lemma~\ref{lem:width} gives the size and derivative bounds on the
circle. In the real part, each Poisson kernel contributes a term
comparable to \(\tau\ell_j^3/D_j(t)^2\), which gives the first
estimate. Since \(B(t)\lesssim D_j(t)\), the denominator bounds
persist along the outward segment of length \(c B(t)\) for small
fixed \(c\). The maximum principle gives the interior bounds.

We now consider the map \(\phi\mapsto\Ima P|_{\T}\).
Conjugation pairs the centers of an odd phase with equal initial
weights, so the image is odd. By \eqref{eq:Pbound} the map preserves
the class for small \(\tau,\eta\). Along a linear interpolation of
two phases, the angular speed of every center is bounded by a
constant times their uniform distance, by implicit differentiation
at the crossing. Differentiating \eqref{eq:P} along this path gives
a uniform Lipschitz constant at most
\[
                 C\tau\sup_t\sum_j \ell_j^2/D_j(t)^2<1/2
\]
for small \(\tau\). Starting at zero, the iterates therefore converge
uniformly. Their centers converge as well by the same speed bound.

To see that the limit still belongs to the prescribed \(C^1\) class,
fix \(\eta\). The sum in \eqref{eq:P} is then finite and the
\(\ell_j\) are fixed and positive. As the centers converge, the images
converge in \(C^1\). Thus the limit belongs to the class and is a
fixed point.
\end{proof}

\subsection{Continuation past the contracted circle}
We apply Lemma~\ref{lem:match} to the displacement from
Lemma~\ref{lem:phase}. The correction at the inner circle must
leave enough room for continuation to the outer curve.

\begin{proposition}\label{prop:deform}
Fix a sufficiently small \(\tau>0\) in Lemma~\ref{lem:phase}.
Use \(B,H\) from \eqref{eq:BM} with centers \(t_j(\phi)\) at its
fixed point and the initial weights \(a_j\).
For all small \(\eta\), the rows admit a real holomorphic solution
\(c_1+b_1 f_*\) on a neighborhood of
\[
              \{s e^{it}:0\le s\le\rho+\beta B(t),\,t\in\R\},
                    \qquad \rho=1-\eta ,
\]
where \(\beta>0\) is a sufficiently small fixed constant.
On each of the curves \(z=\rho e^{it}\) and
\(z=(\rho+\beta B(t))e^{it}\) it satisfies
\begin{equation}\label{eq:cost}
       |f_*(z)|+\sum_{i=2}^p |v_i(z)(c_1(z)+b_1(z)f_*(z))|^{-1}
                                      \le \exp(C H(t)).
\end{equation}
\end{proposition}

\begin{proof}
First fix the matching radius \(r\). We take \(\tau\) small and
then \(\beta\) sufficiently small compared with \(\tau\), both
independently of \(\eta\). After matching the displaced lift to the
inner solution, we estimate its depth in the moving domain and use
this depth to bound the projection.

\noindent\textbf{Step 1. The corrected lift.}
On a fixed compact subannulus about the matching circle,
\(\|P\|_r\lesssim_r \tau\eta\) by \eqref{eq:P} and
\eqref{eq:widthsum}. Lemma~\ref{lem:match} with \(w_0=w e^{-P}\)
gives the outer function
\[
              w_*=w e^{-P}+a q_-,\qquad
              \|q_-\|_r\lesssim_r\tau\eta .
\]
Here \(a\) is from \eqref{eq:factor}. This function extends to the
proposed outer curve, since \(w\) extends through \(\T\).
Uniform convergence gives \(w_*(z)\in G_z\) on fixed compact
subannuli inside \(\T\).

\noindent\textbf{Step 2. Depth in the moving domain.}
We work in the part of the stated closed region near \(\T\).
Write \(\zeta=e^{it}\) and \(z=(1-d)\zeta\), where
\[
        1-d\le\rho+\beta B(t),\qquad
        \eta-\beta B(t)\le d\le d_0
\]
for a sufficiently small fixed \(d_0>0\). Where the outer curve
extends beyond \(\T\), \(d\) may be negative. Set
\[
 \xi=e^{-\ii\phi(t)}w(\zeta),\quad
 D=d+\beta B(t)\ge\eta,\quad S=D+\tau B(t),\quad
 l_\xi(z')=F_{z'}(\xi)
\]
in the chart based at \(\zeta\).
Since \(\phi(t)=\Ima P(\zeta)\), Taylor expansion at \(\zeta\)
and the derivative bound in \eqref{eq:Pbound} give
\begin{equation}\label{eq:depthcalc}
 \frac{w_*(z)-l_\xi(z)}{\xi}
    =-\Rea P(\zeta)-\alpha(t)d
          +O\big((|d|+\tau B(t))^2+\tau|d|+\tau\eta\big),
\end{equation}
where
\[
 \alpha(t)=\frac{\zeta w'(\zeta)}{w(\zeta)}
                   -\frac{\zeta l_\xi'(\zeta)}{\xi}.
\]
Both terms in \(\alpha\) are real since the two functions are
unimodular on the circle. By \eqref{eq:slope} and continuity in
\(\xi\), \(0<c\le\alpha\le C\) uniformly for small \(\eta\).
Writing \(-\alpha d=-\alpha D+\alpha\beta B\), we absorb the
positive term \(\alpha\beta B\) into \(\Rea P(\zeta)\asymp\tau B\)
by taking \(\beta/\tau\) small. The matching error is
\(O(\tau\eta)=O(\tau D)\) since \(D\ge\eta\). Also
\(|d|\le D+\beta B\), so the other errors are \(O(S^2+\tau S)\).
For small \(\tau\) and a sufficiently thin fixed collar, the real
part in \eqref{eq:depthcalc} is therefore at most \(-c_1 S\)
and the modulus is at most \(C_1 S\).

The point \(x_0=\xi+w_*(z)-l_\xi(z)\) thus lies in \(\D\), with
\(1-|x_0|\asymp S\). By \eqref{eq:chords},
\[
 |F_z(x_0)-w_*(z)|\le C S^2\log(K'/S),\qquad
 \dist(F_z(x_0),\partial G_z)\gtrsim S .
\]
Indeed the chord from \(\xi\) to \(x_0\) has length comparable
to \(S\), and every chord from \(x_0\) to \(\T\) has length
at least a fixed multiple of \(S\). The parameter distance is at
most \(C S\). In a sufficiently thin fixed collar the first bound is
smaller than half the second. Hence \(w_*(z)\in G_z\).
By the lower chord bound in \eqref{eq:chords},
\[
  |F_z^{-1}(w_*(z))-x_0|
     \lesssim \big(S^2\log(K'/S)\big)^{1/(1+C S)}=o(S)
                              \quad(S\to0).
\]
We have proved, with \(x=F_z^{-1}(w_*(z))\),
\[
              1-|x|\asymp S,\qquad |x-\xi|\lesssim S .
\]
This gives the inclusion for \(d\le d_0\). Step 1 covers the
remaining annulus between the matching circle and \(|z|=1-d_0\).
The graph of \(w_*\) over the outer curve is compact in the open set
\(\{(z,w):w\in G_z\}\), so the lift stays in \(G_z\) on a neighborhood
of that curve. We now join \(\pi_z(w_*)\) to \(f_0\) across the matching circle
by the argument following Lemma~\ref{lem:match} in
Section~\ref{sec:matching}.

\noindent\textbf{Step 3. Size of the projected solution.}
On both curves \(S\asymp B(t)\), with constants now allowed to
depend on \(\tau,\beta\). By \eqref{eq:projheight}, any height
above one is at most a constant times
\[
               \frac{a_j B(t)}{(B(t)+d(t,t_j))^2}
\]
for a retained center, using the comparable initial weight \(a_j\).
For an omitted center the bound is \(O(\eta/B(t))=O(1)\).
If \(d(t,t_j)\le\ell_j\), the \(j\)-th summand in \(B(t)\) is at
least \(\ell_j/4\). Otherwise the distance alone controls \(D_j(t)\).
Thus \(B(t)+d(t,t_j)\gtrsim D_j(t)\) for every retained center.
By \eqref{eq:BM} all heights are \(O(H(t))\), where \(H(t)\ge1\).
By \eqref{eq:heightlog} this controls the logarithmic size in the
fiber over \(\zeta\). In \eqref{eq:motion} the map \(h_z\) is
uniformly bi-Lipschitz and takes the punctures to their new positions.
The factors \(D_{1i}\) are bounded away from zero on the collar.
Using \eqref{eq:targets} now proves \eqref{eq:cost}.
\end{proof}

\section{Rational approximation on two curves}\label{sec:approximation}
It remains to approximate the solution of Proposition~\ref{prop:deform}.
We work in the variable \(x=z/\rho\), put \(F(x)=f_*(\rho x)\),
and take as outer curve
\[
          \Gamma=\{(1+\Delta(t))e^{it}:t\in\R\},\qquad
          \Delta(t)=\beta B(t)/\rho .
\]
We may reduce \(\beta\) by a fixed factor in
Proposition~\ref{prop:deform}. On \(\T\) we need an error exponentially
small in \(H(t)\), while on \(\Gamma\) the function \(F\) may grow
exponentially in \(H(t)\). We will divide \(F\) on \(\Gamma\) by a
large rational weight whose values on \(\T\) are small enough to
give the desired accuracy.

\subsection{Subdivision and estimates for distant arcs}
To bound the contribution of distant arcs to the sum in
\eqref{eq:fourth}, we first prove
\begin{equation}\label{eq:tails}
       \int_{\T}\frac{B(s)^2}{(B(s)+d(s,t))^2}\dd m(s)
                           \lesssim B(t).
\end{equation}
Fix \(t\), write \(D=d(s,t)\), and split \(B(s)\) into two parts.
The constant \(\eta\) and the summands with \(D_j(s)\ge D_j(t)/2\)
together contribute at most \(4B(t)\) to \(B(s)\). By
\((u+v)^2\le2u^2+2v^2\), the contribution of this part to the
integral is at most twice the integral of
\(\min(1,16B(t)^2/D^2)\), hence at most \(C B(t)\).
For the remaining indices the triangle inequality gives
\(D\ge D_j(t)/2\). Applying Cauchy--Schwarz to the summands in
\eqref{eq:BM} and using \eqref{eq:widthsum}, we obtain
\[
       \left(\sum_{\rm remaining}\frac{\ell_j^3}{D_j(s)^2}\right)^2
                       \lesssim
                \sum_{\rm remaining}\frac{\ell_j^4}{D_j(s)^2}.
\]
We divide by \(D^2\) and integrate, using
\(\int_{\T} D_j(s)^{-2}\dd m(s)\lesssim1/\ell_j\).
This bounds the remaining contribution by
\(C\sum_j\ell_j^3/D_j(t)^2\) and proves \eqref{eq:tails}.

For a small fixed \(\kappa>0\), subdivide the upper semicircle into
intervals \(I_\nu\) on which the integrals of \(dt/B(t)\) lie between
\(\kappa\) and \(2\kappa\). Use the reflected intervals on the lower
semicircle. For the midpoint \(\theta_\nu\) of \(I_\nu\), put
\[
 h_\nu=B(\theta_\nu),\quad m_\nu=\lceil H(\theta_\nu)\rceil,\quad
 L_\nu(t)=\frac{h_\nu}{h_\nu+d(t,\theta_\nu)}.
\]
The lengths of the intervals are comparable to \(h_\nu\).
Indeed the Lipschitz bound for \(B\) controls the oscillation of
\(\log B\) on each interval by \(C\kappa\). Since \(B\lesssim D_j\)
for each \(j\), the same holds for \(\log D_j\). Hence \(B,M_0,H\)
are comparable to their respective midpoint values there.
As \(H\ge1\), \eqref{eq:logcost} implies
\begin{equation}\label{eq:weightcount}
  \sum_\nu m_\nu\lesssim\eta^{-1},\qquad
  \sup_t\sum_\nu m_\nu\log\frac{8}{h_\nu+d(t,\theta_\nu)}
                                            \lesssim\eta^{-1}.
\end{equation}
Indeed the length estimate gives
\(m_\nu\asymp\int_{I_\nu}M_0(s)\dd s\), and for \(s\in I_\nu\) we
have \(\eta+d(t,s)\lesssim h_\nu+d(t,\theta_\nu)\).

We also have the local bound
\begin{equation}\label{eq:fourth}
                      \sum_\nu m_\nu L_\nu(t)^4\lesssim H(t).
\end{equation}
By the same midpoint comparisons, the sum is at most a constant times
\[
      \int_{\T} M_0(s)
                    \frac{B(s)^4}{(B(s)+d(s,t))^4}\dd m(s).
\]
By \(D_j(t)\le D_j(s)+d(s,t)\) and \(B(s)\lesssim D_j(s)\),
\[
         M_0(s)\lesssim M_0(t)(1+d(s,t)/B(s))^2 .
\]
This leaves two powers of \(B(s)/(B(s)+d(s,t))\) in the integrand.
By \eqref{eq:tails} the integral is \(O(M_0(t)B(t))\), proving
\eqref{eq:fourth}.

\subsection{The rational weight}
A Blaschke factor increases the modulus on the outer curve while
leaving it unchanged on the inner circle. To reduce the modulus
on the inner circle we pair it with a second factor whose logarithmic
loss decays as the fourth power in \eqref{eq:fourth}.

\begin{lemma}\label{lem:weight}
For each fixed \(A>0\) there are real polynomials \(P_*,Q_*\) with
\(\max(\deg P_*,\deg Q_*)=O_A(\eta^{-1})\) and \(Q_*\) zero-free
on and inside \(\Gamma\), such that \(D_*=P_*/Q_*\) satisfies
\begin{align}
 \log |D_*(e^{it})|&\le -A H(t),&
 \log |D_*((1+\Delta(t))e^{it})|&\ge A H(t),
                                               \label{eq:two}\\
 \big|\log |Q_*(e^{it})|\big|&\le C_A/\eta .  \label{eq:denom}
\end{align}
Here \(\beta\) is fixed sufficiently small, independently of \(A\).
\end{lemma}

\begin{proof}
\textbf{Step 1. Two factors for one interval.}
Fix \(I_\nu\), write \(h=h_\nu\), and set \(b=1-h\),
\(y=e^{-\ii\theta_\nu}x\). We use the factors
\[
       J_\nu(x)=\frac{y-b}{1-by},\qquad
       R_\nu(x)=\frac{b}{\sqrt{b_+ b_-}}\,
                     \frac{(1-b_+ y)(1-b_- y)}{(1-by)^2},
\]
where \(0<b_\pm<1\) are the unique solutions of
\[
                    \frac{(1-b_\pm)^2}{b_\pm}
                            =(1\pm1/2)\frac{h^2}{b}.
\]
Then \(1-b_\pm\asymp h\). Write \(d=d(t,\theta_\nu)\).
On the radial segment from \(e^{it}\) to \((1+\Delta(t))e^{it}\),
the three linear factors \(1-by,1-b_\pm y\) have moduli
comparable to \(h+d\), since \(\Delta(t)\lesssim\beta(h+d)\)
by the Lipschitz bound for \(B\). We choose \(\beta\) small enough
for this comparison. In particular the poles are outside \(\Gamma\).

On \(\T\), \(|J_\nu|=1\), while on \(\Gamma\)
\[
        \log |J_\nu|\asymp
           E_\nu(t):=\frac{\Delta(t)h}{(h+d)^2}.
\]
Indeed \(|J_\nu|^2-1=(|y|^2-1)(1-b^2)/|1-by|^2\) and \(E_\nu\)
is bounded. On the inner circle
\[
       |R_\nu|^2=1-\frac{h^4}{4|1-by|^4},\qquad
               -\log|R_\nu|\asymp L_\nu(t)^4 .
\]
The identity follows by using
\((b/b_\pm)|1-b_\pm y|^2=|1-by|^2\pm h^2/2\) for \(|y|=1\).
Along the radial segment we have
\[
 \left|\frac{d}{dy}\log\frac{1-b_\pm y}{1-by}\right|
   =\frac{|b-b_\pm|}{|1-b_\pm y|\,|1-by|}
   \lesssim \frac{h}{(h+d)^2}.
\]
Integrating over the segment of length \(\Delta(t)\) gives on \(\Gamma\)
\[
           \log |R_\nu|\ge -C_1 L_\nu(t)^4-C_2 E_\nu(t).
\]

\noindent\textbf{Step 2. The product on the two curves.}
For positive integers \(k,N\) to be chosen independently of \(\eta\),
let
\[
                 D_*=\prod_\nu(R_\nu J_\nu^k)^{N m_\nu}.
\]
On \(\T\) every factor has modulus at most one. For an interval
containing \(t\) we have \(L_\nu(t)\asymp1\) and \(m_\nu\asymp H(t)\),
so \(\log |D_*(e^{it})|\le-c N H(t)\).
On \(\Gamma\), a lower bound for \(N^{-1}\log|D_*|\) is
\[
   (c_1 k-C_2)\sum_\nu m_\nu E_\nu(t)
                         -C_1\sum_\nu m_\nu L_\nu(t)^4 .
\]
On the interval containing \(t\) one has
\(h_\nu\asymp B(t)\), \(m_\nu\asymp H(t)\), and \(E_\nu(t)\gtrsim\beta\).
By \eqref{eq:fourth}, the lower bound on \(\Gamma\) is therefore
at least
\[
 \big((c_1 k-C_2)c_\beta-C_3\big)H(t)
                          \qquad(c_1 k>C_2).
\]
We first choose \(k\) so the coefficient is positive and then take
\(N\) large enough for both inequalities in \eqref{eq:two}.

\noindent\textbf{Step 3. Degree and denominator.}
Let \(Q_*\) be the product of the denominators
\((1-b e^{-\ii\theta_\nu}x)^{(2+k)N m_\nu}\), with \(b=1-h_\nu\)
in the corresponding factor, and set \(P_*=Q_*D_*\).
Conjugate intervals give real coefficients in both polynomials.
Before any cancellation,
\[
 \max(\deg P_*,\deg Q_*)\le(2+k)N\sum_\nu m_\nu=O_A(\eta^{-1})
\]
by \eqref{eq:weightcount}. Since \(|1-by|\asymp h_\nu+d(t,\theta_\nu)\)
on \(\T\), the second estimate in \eqref{eq:weightcount} gives
\eqref{eq:denom} for this same \(Q_*\).
\end{proof}

\subsection{A controller of the required degree}
A polynomial factor in the Cauchy integral keeps the error constant
bounded even where the curves are only \(O(\eta)\) apart. Its value
at one also allows cancellation of the Cauchy denominator.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:sharp}]
\textbf{Step 1. The rational approximant.}
For a constant \(A\) to be fixed below, take \(D_*=P_*/Q_*\) from
Lemma~\ref{lem:weight}. With \(m=\lceil1/\eta\rceil\) and
\(J_m^0(v)=m^{-2}(1+v+\cdots+v^{m-1})^2\), define
\[
 R(x)=\frac1{2\pi\ii}\int_\Gamma
 \frac{F(\xi)}{\xi-x}
 \left(1-\frac{D_*(x)}{D_*(\xi)}J_m^0(x/\xi)\right)\dd\xi .
\]
The Lipschitz curve \(\Gamma\) encloses \(\E\). Multiplying the
parentheses by \(Q_*(x)\) gives a polynomial in \(x\) that vanishes
at \(x=\xi\) because \(J_m^0(1)=1\). After cancellation of \(\xi-x\)
and integration, \(Q_*R\) is a polynomial of degree at most
\(\max(\deg P_*,\deg Q_*)+2m\). It has real coefficients by
conjugation symmetry.

\noindent\textbf{Step 2. Relative error in the row products.}
For \(x=e^{it}\), \(\xi=(1+\Delta(s))e^{is}\), we have
\[
 |J_m^0(x/\xi)|\le\min(1,C\eta^2/|\xi-x|^2),\qquad
           |\xi-x|\gtrsim\eta+d(s,t).
\]
The first inequality follows by geometric summation.
Since \(|d\xi|\lesssim ds\), the integral of
\(|J_m^0(x/\xi)|/|\xi-x|\) over \(\Gamma\) is bounded uniformly,
by integration of \(C\eta^2/(\eta+d(s,t))^3\).
With \(C_0\) the constant in \eqref{eq:cost}, choose \(A>C_0\).
By Cauchy's formula, \eqref{eq:cost} and \eqref{eq:two},
\[
                    |R(e^{it})-F(e^{it})|\le C e^{-A H(t)} .
\]
The constant \(C\) is independent of \(A\) since
\(|F(\xi)/D_*(\xi)|\le1\) on \(\Gamma\).
Each original product on the inner circle has modulus at least
\(e^{-C_0 H(t)}\). Since \(H\ge1\) and the polynomial factors are
bounded, we can increase \(A\) once more to obtain on \(\T\)
\[
 |D_{1i}(\rho x)(R(x)-F(x))|
      \le \tfrac12 |v_i(\rho x)(c_1(\rho x)+b_1(\rho x)F(x))|
                      \qquad (i\ge2).
\]
Since the products on the right are zero-free on \(\E\), we can
apply the maximum principle to the relative errors. The inequalities
hold throughout \(\E\), and the first product is identically one
before we clear the denominator. Thus
\[
             u_*(x)=Q_*(x)\big(c_1(\rho x)+b_1(\rho x) R(x)\big)
\]
is a polynomial column of degree \(O(1/\eta)\) for \(V_\rho\),
and all row products are zero-free on \(\E\).

\noindent\textbf{Step 3. Integer coefficients.}
On each \(I_\nu\), \(H(t)\lesssim m_\nu\lesssim1/\eta\).
By \eqref{eq:cost} and \eqref{eq:denom}, on \(\T\) the column norm
is at most \(\exp(C/\eta)\) and every row product has modulus at least
\(\exp(-C/\eta)\). The same bounds hold throughout \(\E\), by the
maximum principle applied also to reciprocal products.
Cauchy's estimate bounds every coefficient of \(u_*\) by
\(\exp(C/\eta)\) in modulus. We now use the grid from
Section~\ref{sec:interp}, \eqref{eq:round}, with \(B_0=1/\eta\)
and \(N=O(1/\eta)\). For sufficiently large \(C_3\), the mesh
\(2^{-\lceil C_3/\eta\rceil}\) preserves nonvanishing even if we
adjust the constant term of \(Y\) by one mesh unit to ensure
\(Y(e)\ne0\). Clearing the mesh denominator gives an integer column
satisfying \eqref{eq:avoid} for \(V_\rho\), of the same degree or
less, with \(O(1/\eta)\) bits per coefficient.
The plants of \(V_\rho\) are proper for \(\rho\) near one by
continuity.

We have proved \(\nu(V_\rho)\le C/(1-\rho)\).
For large \(n\), choosing \(1-\rho=C'/n\) with \(C'\) sufficiently
large gives degree at most \(n\). Since
\(\|V_\rho-V\|_{\E}\lesssim1-\rho\), we obtain
\(\Delta_n(V)\lesssim1/n\). The two lower bounds from
\eqref{eq:degreearea} in Section~\ref{sec:area} and the comparison
in Section~\ref{sec:gap} now give \eqref{eq:main}.
Section~\ref{sec:subfamilies} proves the assertion on proper subfamilies.
\end{proof}

\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra, accessed through Codex, was used to assist in
developing mathematical arguments, checking symbolic calculations,
drafting and revising the manuscript, and reviewing the proofs and
reproducibility materials. The author takes responsibility for the
mathematical conclusions and the final content of the manuscript.

\end{document}